\documentclass[10pt,a4paper]{article}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools,bm}
\usepackage{booktabs,array,microtype,enumitem}
\usepackage{needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{tikz}
\usepackage{xcolor}
\hypersetup{
  pdftitle={A proof of Long's conjecture for ternary Hamming graphs},
  pdfauthor={Ao Fan and Yongchun Lu},
  pdfsubject={Minimum degree, paths with prescribed ends and Long's conjecture},
  pdfkeywords={Hamming graphs, minimum degree, long paths, long cycles}
}
\usepackage{comment}
\usepackage{xpatch}
\xpatchcmd{\proof}{\itshape}{\bfseries\color{black}\hypersetup{linkcolor=black}}%
  {}{\PackageError{proofstyle}{Could not set the proof heading style}{Check the amsthm proof environment.}}
\makeatletter
\newcommand{\afterstatementskip}{\glueexpr 11pt plus 0.8pt-\parskip\relax}
\g@addto@macro\thm@space@setup{\thm@postskip=\afterstatementskip}
\xpatchcmd{\proof}{\trivlist}
  {\addvspace{-\lastskip}\trivlist\@topsep=\glueexpr 19pt-\baselineskip\relax
   \@topsepadd=\afterstatementskip}
  {}{\PackageError{proofstyle}{Could not set the space before proofs}{Check the amsthm proof environment.}}
\makeatother
\ifdefined\pdfglyphtounicode
  \IfFileExists{glyphtounicode.tex}{\input{glyphtounicode.tex}\pdfgentounicode=1}{}
\fi
\makeatletter
\setlist[enumerate]{itemsep=0pt,
  topsep=\glueexpr 18pt-\baselineskip-\parskip\relax,
  after={\@topsepadd=3pt\relax}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{claim}{Claim}[theorem]

\numberwithin{equation}{section}
\AtBeginDocument{\addtolength{\baselineskip}{0pt plus 0.8pt}}

\title{A proof of Long's conjecture for ternary Hamming graphs}
\author{Ao Fan\thanks{School of Mathematics and Statistics, Zhengzhou University, Zhengzhou, Henan 450001, China, and HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Hungary. Email address \texttt{fanaozzu@163.com}.} \and Yongchun Lu\thanks{Corresponding author. Department of Mathematics, Shanghai University, Shanghai, China, and HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Hungary. Email address \texttt{luyongchun@shu.edu.cn}.}}
\date{}

\begin{document}
\maketitle
\vspace{-1.6em}

\begin{abstract}
A \emph{ternary Hamming graph} is a Cartesian product of triangles. Such graphs are natural analogues of cubes, which are Cartesian products of edges. Long [\emph{Combinatorica} \textbf{33} (2013), 395--428] proved that every subgraph of a cube with minimum degree at least $d$ contains a path of length at least $2^d-1$, which is best possible. For subgraphs of ternary Hamming graphs with minimum degree at least $d\ge 2$, he obtained a path of length at least $2^{d/4}$ and conjectured that there is always a path of length at least $3^{d/2}-1$. For even $d$ this would be best possible, as the Cartesian product of $d/2$ triangles shows. A result of Haslegrave, Hu, Kim, Liu, Luan and Wang [\emph{SIAM J. Discrete Math.} \textbf{36} (2022), 2942--2958] yields a cycle of length at least $3^{d/2-o(d)}$, even when $d$ is only the average degree.

In this paper we prove Long's conjecture. More precisely, we show that every nonempty subgraph of a ternary Hamming graph with minimum degree at least $d$ contains a path on at least $3^k$ vertices if $d=2k$ and on at least $2\cdot 3^k$ vertices if $d=2k+1$, and a cycle on at least as many vertices if $d\ge 2$. All these bounds are best possible, and we characterise the graphs attaining equality for paths. We deduce these results from a stronger statement for $2$-connected graphs, in which both ends of the path are prescribed and the degree condition is imposed only on the remaining vertices.
\end{abstract}
\vspace{-1.6em}
\begin{quotation}
\small
\setlength{\parskip}{0pt}

\end{quotation}

\section{Introduction}\label{sec:intro}

How long a path or a cycle does a lower bound on the degrees of a graph guarantee? All graphs in this paper are finite and simple. For a graph $G$ we write $V(G)$ and $E(G)$ for its vertex set and edge set, $d_G(v)$ for the degree of a vertex $v\in V(G)$, and $\delta(G)$ for its minimum degree. The \emph{order} of a graph is its number of vertices. All paths and cycles are simple, and the \emph{length} of a path or a cycle is its number of edges. Subgraphs need not be induced. Let $d$ be a nonnegative integer. Every nonempty graph of minimum degree at least $d$ contains a path of length at least $d$, since all the neighbours of either end of a longest path lie on the path. This bound is attained by the complete graph on $d+1$ vertices.

The situation is different in the cube. For a nonnegative integer $m$, the $m$-dimensional \emph{cube} is the Cartesian product of $m$ edges, that is, the graph with vertex set $\{0,1\}^m$ in which two strings are adjacent if they differ in exactly one coordinate. Long~\cite{long} proved that every nonempty subgraph $G$ of a cube with $\delta(G)\ge d$ contains a path of length at least $2^d-1$ and, if $d\ge 2$, a cycle of length at least $2^d$. Both bounds are attained by the $d$-dimensional cube.

This paper answers the corresponding question for Cartesian products of triangles. The \emph{ternary Hamming graph} $H(m,3)$ is the Cartesian product of $m$ triangles, that is, the graph with vertex set $\{0,1,2\}^m$ in which two strings are adjacent if they differ in exactly one coordinate (see Figure~\ref{fig:hamming}(a)). Restricting each coordinate to the values $0$ and $1$ gives the $m$-dimensional cube.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[line cap=round,line join=round,
  vertex/.style={circle,draw=black!80,fill=white,line width=.55pt,
    inner sep=0pt,minimum size=5.8mm,font=\small},
  rowedge/.style={draw=blue!72!cyan!85!black,line width=1.05pt},
  coledge/.style={draw=red!78!black,line width=1.05pt,
    preaction={draw=white,line width=3.1pt}}]
  \begin{scope}
    \foreach \i/\y in {0/1.22,1/0,2/-1.22}{
      \foreach \j/\x in {0/-1.85,1/0,2/1.85}
        \coordinate (p\i\j) at (\x,\y);
      \draw[rowedge] (p\i0) -- (p\i2);
    }
    \foreach \i/\h in {0/.72,1/.72,2/-.72}
      \draw[rowedge] (p\i0) .. controls ++(1,\h) and ++(-1,\h) .. (p\i2);
    \foreach \j/\w in {0/-.9,1/.9,2/.9}{
      \draw[coledge] (p0\j) -- (p2\j);
      \draw[coledge] (p0\j) .. controls ++(\w,-.6) and ++(\w,.6) .. (p2\j);
    }
    \foreach \i in {0,1,2}
      \foreach \j in {0,1,2}
        \node[vertex] at (p\i\j) {$\i\j$};
    \node[font=\small] at (0,-2.23) {(a) $H(2,3)$};
  \end{scope}
  \begin{scope}[xshift=7.1cm]
    \foreach \i/\y/\h in {0/1/.72,1/-1/-.72}{
      \foreach \j/\x in {0/-1.85,1/0,2/1.85}
        \coordinate (q\i\j) at (\x,\y);
      \draw[rowedge] (q\i0) -- (q\i2);
      \draw[rowedge] (q\i0) .. controls ++(1,\h) and ++(-1,\h) .. (q\i2);
    }
    \foreach \j in {0,1,2}
      \draw[coledge] (q0\j) -- (q1\j);
    \foreach \i in {0,1}
      \foreach \j in {0,1,2}
        \node[vertex] at (q\i\j) {$\i\j$};
    \node[font=\small] at (0,-2.23) {(b) A triangular prism};
  \end{scope}
\end{tikzpicture}
\caption{The graph $H(2,3)$ and the subgraph obtained by deleting its bottom row. Red edges change the first coordinate and blue edges the second.}
\label{fig:hamming}
\end{figure}

The bound $2^d-1$ already fails for a single triangle, which has minimum degree two and no path of length three. Nevertheless, Long showed that subgraphs of ternary Hamming graphs still contain paths whose length is exponential in the minimum degree.

\begin{theorem}[Long~\cite{long}]\label{th:long-previous}
Every nonempty subgraph of $H(m,3)$ with minimum degree at least $d\ge 2$ contains a path of length at least $2^{d/4}$.
\end{theorem}

How far can the bound in Theorem~\ref{th:long-previous} be improved? For every nonnegative integer $k$, the graph $H(k,3)$ is $2k$-regular and has $3^k$ vertices. Thus for even $d$ no bound greater than $3^{d/2}-1$ is possible. Long conjectured that this bound can always be achieved.

\begin{conjecture}[Long~\cite{long}]\label{conj:long}
Every nonempty subgraph of $H(m,3)$ with minimum degree at least $d$ contains a path of length at least $3^{d/2}-1$.
\end{conjecture}

For odd $d$ a slight modification of this example suggests a stronger bound. Deleting one row of $H(2,3)$ leaves a triangular prism, which is $3$-regular and has six vertices (see Figure~\ref{fig:hamming}(b)). More generally, for $d=2k+1$ we restrict the first coordinate of $H(k+1,3)$ to the values $0$ and $1$. This gives two copies of $H(k,3)$ joined by a perfect matching between corresponding vertices. The resulting graph is $d$-regular and has $2\cdot 3^k$ vertices.

Haslegrave, Hu, Kim, Liu, Luan and Wang~\cite{crux} obtained the correct exponential rate, even under a hypothesis on the average degree. They proved that every subgraph of $H(m,3)$ with average degree $d$ contains a cycle of length at least $3^{d/2-o(d)}$ as $d\to\infty$, and they remarked that it would be interesting to obtain exact results.

Our main result settles Conjecture~\ref{conj:long} and gives sharp bounds for both paths and cycles in terms of the minimum degree.

\Needspace{12\baselineskip}
\begin{theorem}\label{th:long}
Let $G$ be a nonempty subgraph of $H(m,3)$ and let $d\ge 0$ be an integer with $\delta(G)\ge d$. Set
\begin{equation}\label{eq:bound}
   F_d=
   \begin{cases}
      3^{d/2}, & \text{if $d$ is even},\\
      2\cdot 3^{(d-1)/2}, & \text{if $d$ is odd}.
   \end{cases}
\end{equation}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G$ contains a path on at least $F_d$ vertices.
\item If $d\ge 2$, then $G$ contains a cycle on at least $F_d$ vertices.
\end{enumerate}
Both bounds are best possible.
\end{theorem}

For even $d$, Theorem~\ref{th:long}\textup{(i)} gives precisely the bound in Conjecture~\ref{conj:long}. For odd $d$ it gives a path of length at least $2\cdot 3^{(d-1)/2}-1$, which exceeds $3^{d/2}-1$.

The examples above are $d$-regular graphs on exactly $F_d$ vertices. For every $m\ge\lceil d/2\rceil$, they can be embedded in $H(m,3)$ by fixing the remaining coordinates, so both bounds are best possible. In particular, Theorem~\ref{th:long}\textup{(i)} and these examples show that $F_d$ is the least possible order of a nonempty subgraph of $H(m,3)$ with minimum degree at least $d$. Equality holds in Theorem~\ref{th:long}\textup{(i)} if and only if every component of $G$ is such an example, up to permutations of the coordinates and of the values in each coordinate (see Corollary~\ref{co:equality}).

Can the ends of the path in Theorem~\ref{th:long} be prescribed? For $2$-connected subgraphs of a cube, Long showed that the bound $2^d-1$ on the length remains valid for paths with prescribed ends, with one necessary exception. If two distinct vertices of the $d$-dimensional cube differ in an even number of coordinates, then every path joining them has even length and hence misses at least one vertex of the cube. In his result the degree condition is imposed only on the vertices other than the two ends. For ternary Hamming graphs no exception arises.

\Needspace*{5\baselineskip}
\begin{theorem}\label{th:root}
Let $a,b$ be distinct vertices of a $2$-connected subgraph $G$ of $H(m,3)$ and let $d\ge 0$ be an integer. If $d_G(v)\ge d$ for every $v\in V(G)\setminus\{a,b\}$, then $G$ contains an $a$--$b$ path on at least $F_d$ vertices, where $F_d$ is defined by~\eqref{eq:bound}.
\end{theorem}

For $d\ge 2$ the examples above are $2$-connected, so the bound in Theorem~\ref{th:root} is best possible as well.
In Section~\ref{sec:prelim} we deduce Theorem~\ref{th:long} from Theorem~\ref{th:root}, characterise the graphs attaining equality in Theorem~\ref{th:long}\textup{(i)} and prove Theorem~\ref{th:root} for $d\le 4$. In Section~\ref{sec:split} we complete the proof by induction on $d$. If we split the graph according to whether a fixed coordinate takes a given value, a vertex with that value loses at most two neighbours and any other vertex loses at most one. For odd $d\ge 5$, even if we could join the two paths obtained by induction, the bound $F_{d-2}+F_{d-1}$ would fall short of $F_d$. We therefore reassign components one at a time to partition the vertex set of a counterexample of minimum order into three connected sets. Depending on how these sets are linked, we join and extend either three paths on at least $F_{d-2}$ vertices each or two paths on at least $F_{d-1}$ vertices each. This gives the required path between the prescribed ends, since $3F_{d-2}=F_d$ and $2F_{d-1}\ge F_d$ for all $d\ge 2$.

\section{Preliminaries}\label{sec:prelim}

For $S\subseteq V(G)$, let $G[S]$ denote the subgraph induced by $S$ and let $G-S=G[V(G)\setminus S]$. We often identify a set of vertices with the subgraph it induces and omit braces when deleting a single vertex. An \emph{external neighbour} of $S$ is a vertex outside $S$ adjacent to a vertex of $S$. We write $G+uv$ for the graph obtained from $G$ by adding the edge $uv$ if it is absent. Auxiliary edges added to test connectivity need not belong to $H(m,3)$ and do not count towards the degree requirements in our path results. Paths are \emph{disjoint} if they have no vertex in common. For vertex sets $S,T$, an \emph{$S$--$T$ path} has one end in $S$, the other in $T$ and no internal vertex in $S\cup T$. A single vertex of $S\cap T$ counts as a path of length zero.

A graph is \emph{$k$-connected} if it has more than $k$ vertices and remains connected after the deletion of any set of fewer than $k$ vertices. A \emph{block} of a connected graph of order at least two is a maximal $2$-connected subgraph or a bridge together with its ends. The incidence graph of the blocks and the cut vertices is a tree, called the \emph{block tree} (see Lemma~3.1.4 in~\cite{diestel}). If the graph has more than one block, a block that is a leaf of this tree is an \emph{end block}. It contains a unique cut vertex, which we call its \emph{attachment}, and the set of its other vertices is its \emph{interior}, as in~\cite{long}.

We use Menger's theorem in the following form (see Theorem~3.3.1 in~\cite{diestel}).

\begin{theorem}[Menger~\cite{menger}]\label{th:menger}
For any two vertex sets $S,T$ in a graph, the maximum number of disjoint $S$--$T$ paths equals the minimum size of a vertex set meeting every $S$--$T$ path.
\end{theorem}

We also need four standard facts about $2$-connected graphs. Parts~\textup{(i)} and~\textup{(ii)} of the next lemma follow from Harary's Theorem~3.3, and parts~\textup{(iii)} and~\textup{(iv)} from Lemma~3.2 of Li and Ning. In their version of~\textup{(iv)}, the new vertex has exactly one neighbour in the interior of each end block. Adding further edges preserves $2$-connectivity.

\Needspace{8\baselineskip}
\begin{lemma}[Harary~\cite{harary}, Li and Ning~\cite{lining}]\label{le:two}
The following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Any two distinct vertices of a $2$-connected graph lie on a common cycle.
\item Any two distinct vertices of a $2$-connected graph are joined by a path through any prescribed edge.
\item Let $v$ be a vertex of a $2$-connected graph $G$ whose neighbours are pairwise adjacent. If $G-v$ has at least three vertices, then $G-v$ is $2$-connected.
\item Let $D$ be a connected graph with a cut vertex. Every graph obtained from $D$ by adding a new vertex with a neighbour in the interior of each end block of $D$ is $2$-connected.
\end{enumerate}
\end{lemma}

When two vertices separate a subgraph from the rest of the graph, we can often apply induction in one of its blocks. To make this precise, let $u,v$ be distinct vertices of a connected graph $D$. We call $D$ a \emph{chain of blocks} from $u$ to $v$ if either $D$ has a single block, or the block tree of $D$ is a path, neither $u$ nor $v$ is a cut vertex of $D$, and $u,v$ lie in the two end blocks, one in each. The \emph{terminals} of a block of the chain are the cut vertices of $D$ in this block together with those of $u,v$ that it contains. Thus every block of the chain has exactly two terminals. The \emph{internal vertices} of the chain are all its vertices other than $u,v$.

Part~\textup{(i)} of the next lemma is immediate if $D$ is the whole graph. Otherwise $u,v$ separate the remaining vertices of $D$ from the rest of the graph, and Lemma~3.2 of Li and Ning applies. For a version allowing multiple edges, see Lemma~3 of Richter~\cite{richter}. Ellingham, Shan, Ye and Zha proved~\textup{(ii)} for the graph obtained by deleting an edge $uv$ from a $2$-connected graph. If $uv\in E(D)$, then $D$ itself is $2$-connected and forms a single block.

\Needspace{8\baselineskip}
\begin{lemma}[Li and Ning~\cite{lining}, Ellingham, Shan, Ye and Zha~\cite{ellingham}]\label{le:chain}
Let $D$ be a graph of order at least three and let $u,v$ be distinct vertices of $D$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $D$ is an induced subgraph of a $2$-connected graph and only $u,v$ can have neighbours outside $D$, then $D+uv$ is $2$-connected.
\item If $D+uv$ is $2$-connected, then $D$ is a chain of blocks from $u$ to $v$.
\end{enumerate}
\end{lemma}

We shall use the following properties of a chain of blocks $D$ from $u$ to $v$. Every vertex of a block of the chain other than its terminals has the same degree in this block as in $D$. If all blocks are bridges, then $D$ is a path. Hence, if $D$ has internal vertices and all of them have degree at least three in $D$, then $D$ contains a $2$-connected block. Finally, any path between the terminals of a block extends along the chain to a $u$--$v$ path in $D$.

We now turn to the ambient graph $H(m,3)$. Fix a coordinate. The strings with a given value in this coordinate form a \emph{layer}, and a \emph{layer component} of a subgraph $G$ of $H(m,3)$ is a component of the subgraph of $G$ induced by a layer. The layer and the layer component of a vertex are those containing it. A \emph{coordinate line} consists of the three strings obtained by fixing all coordinates but one, and the remaining coordinate is its \emph{direction}. Part~\textup{(i)} of the next lemma is a special case of Theorem~9.2.1 of Brouwer, Cohen and Neumaier~\cite{bcn}. We include the short proof of the lemma for completeness.

\Needspace{8\baselineskip}
\begin{lemma}\label{le:local}
The graph $H(m,3)$ and its subgraphs have the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two adjacent vertices of $H(m,3)$ have exactly one common neighbour, and two distinct nonadjacent vertices have at most two.
\item Every triangle in $H(m,3)$ is a coordinate line, and a vertex off a coordinate line has at most one neighbour on it.
\item Fix a coordinate and let $G$ be a subgraph of $H(m,3)$. The two ends of an edge of $G$ between distinct layer components differ only in the fixed coordinate. Consequently, a vertex outside a layer component has at most one neighbour in it, and every vertex has at most two neighbours outside its own layer component.
\end{enumerate}
\end{lemma}
\begin{proof}
A common neighbour of two vertices differs from each of them in exactly one coordinate, so two vertices with a common neighbour differ in at most two coordinates. If they differ in one coordinate, their only common neighbour is the third vertex of the coordinate line through them. If they differ in two coordinates, a common neighbour agrees with one of them in the first of these coordinates and with the other in the second, which leaves two possibilities. This proves~\textup{(i)}. By~\textup{(i)}, the three vertices of a triangle lie on a coordinate line. A vertex off a coordinate line differs from all its vertices in some coordinate other than the direction of the line, so it can only be adjacent to the vertex of the line with which it agrees in the direction. This proves~\textup{(ii)}. Finally, two adjacent vertices of $G$ in the same layer belong to the same layer component, and two adjacent vertices in distinct layers differ only in the fixed coordinate, so they lie on a coordinate line in the direction of this coordinate. This gives~\textup{(iii)}.
\end{proof}

We first deduce Theorem~\ref{th:long} from Theorem~\ref{th:root}.

\begin{proof}[Proof of Theorem~\ref{th:long}]
For $d=0$ a single vertex is the required path, and for $d=1$ an edge. Suppose that $d\ge 2$. It suffices to prove~\textup{(ii)}, since every cycle contains a path on the same vertices. Choose a component of $G$. It has at least three vertices. If it is $2$-connected, let $R$ be the component itself and let $ab$ be any of its edges. Otherwise the component has a cut vertex and hence an end block $R$. Every vertex in the interior of $R$ has all its neighbours in $R$ and thus degree at least $d\ge 2$ in $R$, so $R$ is not a bridge and is therefore $2$-connected. In this case let $a$ be the attachment of $R$ and let $b$ be a neighbour of $a$ in $R$. In either case every vertex of $R$ other than $a,b$ has degree at least $d$ in $R$, and Theorem~\ref{th:root} gives an $a$--$b$ path in $R$ on at least $F_d\ge 3$ vertices. This path does not contain the edge $ab$, so adding this edge gives a cycle on the same vertices. The examples in Section~\ref{sec:intro} show that both bounds are best possible.
\end{proof}

To characterise equality for paths, we first use the cycle bound to determine the order of each component. We then adapt the layer argument used in the proof of Lemma~4 of Lu~\cite{lu}.

\Needspace*{6\baselineskip}
\begin{corollary}\label{co:equality}
Let $G$ be a nonempty subgraph of $H(m,3)$ and let $d\ge 0$ be an integer with $\delta(G)\ge d$. Set $k=\lfloor d/2\rfloor$ and let $F_d$ be defined by~\eqref{eq:bound}. A longest path in $G$ has exactly $F_d$ vertices if and only if every component of $G$ is an induced subgraph of $H(m,3)$ whose vertex set has the following form. In $k$ coordinates all three values are allowed and, if $d$ is odd, in one further coordinate exactly two values are allowed. All other coordinates are fixed, and the vertex set consists of all strings with allowed values.
\end{corollary}
\begin{proof}
The components described have order $F_d$, so sufficiency follows from Theorem~\ref{th:long}\textup{(i)}. For necessity, suppose that a longest path in $G$ has exactly $F_d$ vertices. We first show that every component of $G$ has order $F_d$. This holds for $d=0$, when $G$ has no edge, and for $d=1$, when every component is a single edge. Let $d\ge 2$ and let $C$ be a component of $G$. By Theorem~\ref{th:long}\textup{(ii)}, $C$ contains a cycle on at least $F_d$ vertices. This cycle has exactly $F_d$ vertices, as a longer cycle would contain a longer path. If some vertex of $C$ lay outside the cycle, then some such vertex would be adjacent to the cycle, and starting there and then going around the cycle would give a path on $F_d+1$ vertices. Thus $C$ has order $F_d$.

It remains to show that every subgraph $C$ of $H(m,3)$ of order $F_d$ with $\delta(C)\ge d$ has the stated form. We use induction on $d$. The cases $d\le 1$ are immediate, as $C$ is then a single vertex or a single edge. Let $d\ge 2$ and fix a coordinate that takes $t\in\{2,3\}$ distinct values on $V(C)$. By Lemma~\ref{le:local}\textup{(iii)}, each vertex of $C$ has at most $t-1$ neighbours outside its own layer. Hence each of the $t$ nonempty layers induces a subgraph of $C$ of minimum degree at least $d-t+1$. By Theorem~\ref{th:long}\textup{(i)}, each such subgraph has at least $F_{d-t+1}$ vertices. Together with~\eqref{eq:bound} this gives
\[
    F_d=|V(C)|\ge tF_{d-t+1}\ge F_d.
\]
Thus equality holds throughout. For $t=2$ this requires $d$ to be odd by~\eqref{eq:bound}. Each nonempty layer induces a subgraph of order $F_{d-t+1}$. By induction this subgraph has the stated form with $d-t+1$ in place of $d$, so it is regular of degree $d-t+1$. Consequently every vertex of $C$ has a neighbour in each of the other $t-1$ nonempty layers, and this neighbour differs from it only in the fixed coordinate. It follows that the nonempty layers have the same projection onto the remaining coordinates and that $C$ contains all edges of $H(m,3)$ between them. Hence $C$ has the stated form, where the fixed coordinate is one of those with $t$ allowed values.
\end{proof}

For each nonnegative integer $d$, let $P_d$ denote the assertion of Theorem~\ref{th:root} for this $d$. We call the two prescribed vertices $a,b$ the \emph{roots}. A triple $(G,a,b)$ is a \emph{counterexample} to $P_d$ if $G$ is a $2$-connected subgraph of $H(m,3)$, $a,b$ are distinct vertices of $G$, every vertex of $G$ other than $a,b$ has degree at least $d$, and $G$ contains no $a$--$b$ path on at least $F_d$ vertices, where $F_d$~is~defined by~\eqref{eq:bound}. We first rule out vertex cuts of size two in a counterexample of minimum order, after adding the edge between its roots.

\begin{lemma}\label{le:min}
Let $d\ge 3$. If $(G,a,b)$ is a counterexample to $P_d$ of minimum order, then $G+ab$ is $3$-connected.
\end{lemma}
\begin{proof}
Let $H=G+ab$. Some vertex other than $a,b$ has degree at least three, so $H$ has at least four vertices. Suppose that $\{u,v\}$ is a vertex cut of $H$. The roots outside $\{u,v\}$ lie in the same component of $H-\{u,v\}$, since $ab\in E(H)$. Hence some component $D$ of $H-\{u,v\}$ contains neither root. All external neighbours of $D$ in $G$ lie in $\{u,v\}$, and both $u$ and $v$ are such neighbours, as $G$ is $2$-connected. By Lemma~\ref{le:chain}, the graph $G[D\cup\{u,v\}]$ is a chain of blocks from $u$ to $v$. Its internal vertices are the vertices of $D$. They are not roots and have all their neighbours in the chain, so they have degree at least $d\ge 3$ there. Hence the chain has a $2$-connected block $R$. Every vertex of $R$ other than its terminals has degree at least $d$ in $R$, and $R$ has smaller order than $G$. By the minimality of $G$, the terminals of $R$ are joined in $R$ by a path on at least $F_d$ vertices. This path extends along the chain to a $u$--$v$ path $Q$ on at least $F_d$ vertices. All internal vertices of $Q$ lie in $D$.

By Lemma~\ref{le:chain}\textup{(i)}, the graph $(G-D)+uv$ is $2$-connected. It contains both roots, so by Lemma~\ref{le:two}\textup{(ii)} it has an $a$--$b$ path through the edge $uv$. Replacing this edge by $Q$ gives an $a$--$b$ path on at least $F_d$ vertices in $G$, a contradiction.
\end{proof}

For $d\le 2$, a cycle through the two roots already gives a path on the required number of vertices.

\Needspace*{6\baselineskip}
\begin{lemma}\label{le:small}
Let $d\in\{0,1,2\}$ and let $a,b$ be distinct vertices of a $2$-connected subgraph $G$ of $H(m,3)$. If $d_G(v)\ge d$ for every $v\in V(G)\setminus\{a,b\}$, then $G$ contains an $a$--$b$ path on at least $F_d$ vertices, where $F_d$~is~defined by~\eqref{eq:bound}.
\end{lemma}
\begin{proof}
By Lemma~\ref{le:two}\textup{(i)}, $a$ and $b$ lie on a common cycle. One of the two $a$--$b$ paths on this cycle has at least three vertices, and $F_d\le 3$ for $d\le 2$.
\end{proof}

The case $d=3$ also uses the local structure of $H(m,3)$.

\begin{lemma}\label{le:base}
Let $a,b$ be distinct vertices of a $2$-connected subgraph $G$ of $H(m,3)$. If every vertex of $G$ other than $a,b$ has degree at least three, then $G$ contains an $a$--$b$ path on at least $F_3$ vertices, where~$F_3=6$~by~\eqref{eq:bound}.
\end{lemma}
\begin{proof}
Suppose that $(G,a,b)$ is a counterexample to $P_3$ of minimum order. Then $H=G+ab$ is $3$-connected by Lemma~\ref{le:min}.

We first show that $G$ has at least six vertices. The degree condition excludes order three. If $G$ had order four, the two vertices other than $a,b$ would be adjacent to each other and to both roots, so they would be adjacent vertices with two common neighbours, contrary to Lemma~\ref{le:local}\textup{(i)}. Suppose that $G$ has order five. Two nonadjacent vertices other than $a,b$ would have the three remaining vertices as common neighbours, which is again impossible. Thus the three vertices other than the roots form a triangle, which is a coordinate line by Lemma~\ref{le:local}\textup{(ii)}. Each of them has a neighbour among the roots, so at least three edges join the roots to this line. This is impossible, as each root is off the line and has at most one neighbour on it.

Let $P$ be a longest $a$--$b$ path in $G$. It has at least three vertices by Lemma~\ref{le:two}\textup{(i)} and at most five by assumption, so $G-V(P)$ is nonempty. Let $C$ be a component of $G-V(P)$. All external neighbours of $C$ in $H$ lie on $P$. Since $H$ is $3$-connected and $P$ has at least three vertices, at least three vertices of $P$ have a neighbour in $C$. No two of them are consecutive on $P$, since a detour through $C$ would lengthen $P$. Hence $P=v_0v_1v_2v_3v_4$ with $v_0=a$ and $v_4=b$, and the vertices of $P$ with a neighbour in $C$ are precisely $v_0,v_2,v_4$.

If $v_0$ and $v_2$ had distinct neighbours $x,y$ in $C$, we could replace the segment $v_0v_1v_2$ of $P$ by a path from $v_0$ through $x$ and $y$ to $v_2$ with all internal vertices in $C$, which has length at least three. Thus $v_0$ and $v_2$ have the same unique neighbour in $C$, and the same holds for $v_2$ and $v_4$. Consequently all edges between $C$ and $P$ have a common end $w$ in $C$. As $G$ is $2$-connected, $C$ consists of $w$ alone. Replacing $v_1$ by $w$ on $P$ gives another longest $a$--$b$ path, and $v_1$ lies outside it. Applying the argument above to this path shows that $v_1$ is also adjacent to $v_0,v_2,v_4$. Thus the distinct vertices $v_1,w$ have three common neighbours, contrary to Lemma~\ref{le:local}\textup{(i)}.
\end{proof}

For the induction we shall use paths through end blocks on one or both sides of a partition. A \emph{rooted graph} is a connected graph together with a specified vertex, its \emph{root}. Let $D$ be a rooted graph of order at least two. If $D$ has more than one block, an end block of $D$ is \emph{remote} if its interior does not contain the root. If $D$ has just one block, which may be a single edge, we regard this block as remote, with the root as its attachment and the set of the remaining vertices as its interior. For a cut vertex $x$, part~\textup{(iii)} of the next lemma is a rooted form of Lemma~1 of Li, Broersma and Zhang~\cite{li}.

\Needspace{8\baselineskip}
\begin{lemma}\label{le:remote}
Let $D$ be a rooted graph of order at least two with root $s$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $D$ has a remote block. If every vertex of $D$ other than $s$ has degree at least two, then every remote block of $D$ is $2$-connected.
\item Deleting the interiors of any set of remote blocks of $D$ leaves a connected graph that contains $s$ and the attachments of these blocks.
\item For every vertex $x$ of $D$, each component of $D-x$ that does not contain $s$ contains the interior of a remote block of $D$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $D$ has a single block, the three statements follow from our convention, as the interior of this block is $V(D)\setminus\{s\}$ and the block is $2$-connected unless it is a single edge. Suppose that $D$ has more than one block. The block tree has at least two leaves, and $s$ lies in the interior of at most one end block, so $D$ has a remote block. An end block that is a bridge has a vertex of degree one in its interior, which gives~\textup{(i)}. The vertices in the interior of an end block lie in no other block, and deleting leaves from the block tree leaves a tree. Hence the blocks that are not deleted, together with the attachments of the deleted ones, form a connected graph, and this graph contains $s$. This gives~\textup{(ii)}. To prove~\textup{(iii)}, let $C$ be a component of $D-x$ with $s\notin C$. If $x$ is not a cut vertex, then $x=s$ and $C=D-s$ contains the interior of every remote block. If $x$ is a cut vertex, then the blocks of $D$ contained in $D[C\cup\{x\}]$ and the cut vertices of $D$ in $C$ form a component of the forest obtained from the block tree by deleting the node $x$. Some leaf of the block tree lies in this component. It is an end block of $D$ whose interior does not contain the cut vertex $x$ and hence lies in $C$, and this block is remote, as $s\notin C$.
\end{proof}

In~\cite{long}, two vertices on one side of a partition are joined to its root and to the attachment of an end block by two disjoint paths. We need a version of this step in which one remote block may be excluded.

\Needspace{10\baselineskip}
\begin{lemma}\label{le:links}
Let $D$ be a rooted graph with root $s$, and let $p_1,p_2$ be distinct vertices of $D$ outside the interiors of all its remote blocks. Suppose that at most one remote block of $D$ is designated as \emph{excluded}. Then one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are two disjoint paths in $D$ that join $p_1,p_2$, in some order, to $s$ and to the attachment of a remote block $E$ that is not excluded. Both paths avoid the interiors of all remote blocks.
\item A block $L$ with attachment $c$ and interior $I$ is excluded, and there is a vertex $u\in V(D)\setminus(I\cup\{c\})$ with the following properties. The component $C$ of $D-(I\cup\{u\})$ containing $c$ contains neither $s$ nor a vertex in the interior of a remote block. Moreover, $\{p_1,p_2\}\subseteq C\cup\{u\}$, and $D[C\cup\{u\}]$ is a chain of blocks from $u$ to $c$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $p_1,p_2$ are distinct and lie outside the interiors of all remote blocks, $D$ has more than one block. Let $J$ be the graph obtained from $D$ by adding a new vertex $f$ adjacent to $s$ and to all vertices in the interiors of the remote blocks. An end block of $D$ that is not remote contains $s$ in its interior, so $f$ has a neighbour in the interior of every end block, and $J$ is $2$-connected by Lemma~\ref{le:two}\textup{(iv)}. Let $J'=J$ if no block is excluded, and let $J'=J-I$ if a block $L$ with attachment $c$ and interior $I$ is excluded. In both cases $J'-f$ is connected by Lemma~\ref{le:remote}\textup{(ii)}, and so is $J'$.

Suppose first that $J'$ contains two disjoint $\{p_1,p_2\}$--$\{s,f\}$ paths. One of them ends at $s$ and the other at $f$. The path ending at $s$ does not contain $f$. It starts and ends outside the interiors of the remote blocks and cannot pass through the attachment of such a block twice, so it avoids all these interiors. On the path ending at $f$, the neighbour of $f$ lies in the interior of a remote block. Let $E$ be the first remote block whose interior this path meets. Then $E$ is not excluded, and the path enters the interior of $E$ from the attachment of $E$. We stop the path at this attachment. The two paths obtained in this way satisfy~\textup{(i)}.

Suppose now that there are no two such paths. By Theorem~\ref{th:menger}, some vertex $u$ meets every $\{p_1,p_2\}$--$\{s,f\}$ path in $J'$. Since $J'-f$ is connected and contains $p_1,p_2$ and $s$, we have $u\ne f$. If no block were excluded, then $J'-u=J-u$ would be connected and would contain $f$ and one of $p_1,p_2$, which is impossible. Hence a block $L$ is excluded. Let $C$ be a component of $J'-u$ containing one of $p_1,p_2$. Then $C$ contains neither $s$ nor $f$. As $J-u$ is connected, $C$ has a neighbour in $I$. The only external neighbours of $I$ in $J$ are $c$ and $f$, so $c\in C$. Thus $u\ne c$, the component $C$ does not depend on the choice made, and $\{p_1,p_2\}\subseteq C\cup\{u\}$. Since $f\notin C$, the set $C$ contains no neighbour of $f$. Hence $C$ contains neither $s$ nor a vertex in the interior of a remote block, and it is a component of $D-(I\cup\{u\})$.

It remains to show that $D[C\cup\{u\}]$ is a chain of blocks from $u$ to $c$. In $J$, the only vertices of $C\cup\{u\}$ that can have neighbours outside this set are $u$ and $c$. If $|C|\ge 2$, the assertion follows from Lemma~\ref{le:chain}, applied to the induced subgraph $J[C\cup\{u\}]=D[C\cup\{u\}]$ of $J$. If $C=\{c\}$, then $c$ is adjacent to $u$, since $D-I$ is connected, and the chain is the single edge $uc$.
\end{proof}

To find a path through two specified blocks, we shall contract their interiors and look for a cycle through three marked edges. By a theorem of Lov\'asz (see Exercise~6.67 in~\cite{lovasz}), three distinct edges of a $3$-connected graph that are not all incident with one vertex lie on a common cycle if and only if deleting them leaves the graph connected. Since contraction can destroy $3$-connectivity, we need a version of this theorem for arbitrary graphs. A \emph{proper separation} of a graph $J$ is a pair of edge-disjoint subgraphs $J_1,J_2$ with union $J$ such that each has a vertex outside the other. Its \emph{order} is $|V(J_1)\cap V(J_2)|$. Consider three distinct edges of a graph that are not all incident with one vertex. Ma, Xie and Yu showed that some cycle contains all three, or the graph has a proper separation of order at most two in which one side contains exactly one of the three edges, or the three edges lie in a component that is disconnected by their deletion. A proper separation of a $2$-connected graph has order at least two, which gives the following special case.

\Needspace*{9\baselineskip}
\begin{lemma}[Ma, Xie and Yu~\cite{mxy}]\label{le:lovasz}
Let $J$ be a $2$-connected graph with three distinct marked edges. Suppose that no vertex is incident with all three and that deleting the marked edges leaves $J$ connected. If no cycle of $J$ contains all three marked edges, then $J$ has a proper separation of order two in which one side contains exactly one marked edge.
\end{lemma}

In the contracted graph a separation of this kind can isolate an attachment of degree two. In the proof of the next lemma we suppress such attachments before applying Lemma~\ref{le:lovasz}.

\Needspace{10\baselineskip}
\begin{lemma}\label{le:circle}
Let $G$ be a $2$-connected graph, let $a,b$ be distinct vertices of $G$, and suppose that $H=G+ab$ is $3$-connected. Let $V(G)$ be partitioned into two sets $A\ni a$ and $B\ni b$ that induce connected subgraphs, rooted at $a$ and $b$, respectively. Let $L_1,L_2$ be two distinct $2$-connected blocks, each of which is a remote block of $A$ or of $B$, with attachments $c_1,c_2$ and interiors $I_1,I_2$. Suppose that
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $L_1,L_2$ are blocks of the same part, then this part remains connected after the deletion of its root,
\item no edge joins $I_1$ to $I_2$, and
\item some edge other than $ab$ joins $A-(I_1\cup I_2)$ to $B-(I_1\cup I_2)$.
\end{enumerate}
Then $G$ contains an $a$--$b$ path $P$ such that, for each $i\in\{1,2\}$, the vertices of $L_i$ on $P$ form a subpath $P_i$ from $c_i$ to a vertex $x_i\in I_i$, and the neighbour of $x_i$ on $P$ outside $P_i$ lies in the part not containing $L_i$. Moreover, replacing $P_1$ and $P_2$ by arbitrary paths in $L_1$ and $L_2$ with the same ends gives again an $a$--$b$ path.
\end{lemma}
\begin{proof}
Let $A_0=A-(I_1\cup I_2)$ and $B_0=B-(I_1\cup I_2)$. By Lemma~\ref{le:remote}\textup{(ii)}, these graphs are connected, and they contain $a$ and $b$, respectively. In $H$, contract each $I_i$ to a single vertex $z_i$, delete the loops and replace parallel edges by single edges. Let $J$ be the resulting graph, and mark its edges $ab$, $c_1z_1$ and $c_2z_2$. We shall find a cycle in $J$ through the three marked edges and then expand $z_1,z_2$ to paths in $L_1,L_2$. By~\textup{(ii)}, the vertices $z_1,z_2$ are not adjacent in $J$.

For $i\in\{1,2\}$, let $D_i$ be the member of $\{A_0,B_0\}$ containing $c_i$ and let $D_i'$ be the other member. We write $j$ for the index other than $i$. The only neighbour of $z_i$ in $D_i$ is $c_i$, as $I_i$ is the interior of an end block. Moreover, $z_i$ has at least two neighbours in $D_i'$. Otherwise all external neighbours of $I_i$ in $H$ would lie in a set consisting of $c_i$ and at most one vertex of $D_i'$, and deleting this set would separate $I_i$ from $I_j$ in $H$.

We first examine the vertex cuts of size two created by the contractions.

\begin{claim}\label{cl:cuts-J}
The graph $J$ is $2$-connected, and every vertex cut of size two has the form $\{z_i,w\}$ with $w\in A_0\cup B_0$. If $w\in D_i$, then $J-\{z_i,w\}$ has exactly two components, one of which is $\{c_i\}$.
\end{claim}
\begin{proof}
Since $H$ is $3$-connected, deleting at most two vertices other than $z_1,z_2$ leaves $J$ connected. Deleting one or both of $z_1,z_2$ also leaves $J$ connected, as $A_0$ and $B_0$ are connected and joined by the edge $ab$. Thus $J$ is $2$-connected and its vertex cuts of size two have the stated form.

Consider such a cut with $w\in D_i$. One component of $J-\{z_i,w\}$ contains $D_i'$. It also contains $z_j$. Indeed, if $D_j=D_i'$, then $z_j$ is adjacent to $c_j\in D_i'$, and otherwise $z_j$ has at least two neighbours in $D_i'$. Unless $w$ is the root of $D_i$, the edge $ab$ joins this root to $D_i'$. Let $W$ be any other component. Then $W\subseteq D_i-w$. In $H$, every edge leaving $W$ ends at $w$ or joins $c_i$ to $I_i$. If $c_i\notin W$, then $w$ would be a cut vertex of $H$. If $c_i\in W$ and $W\ne\{c_i\}$, then $\{w,c_i\}$ would be a vertex cut of $H$. Hence $W=\{c_i\}$, and the neighbours of $c_i$ in $J$ are precisely $z_i$ and $w$.
\end{proof}

To eliminate the cuts in Claim~\ref{cl:cuts-J} with $w\in D_i$, we suppress each $c_i$ whose only neighbours in $J$ are $z_i$ and a vertex $w\in D_i$. That is, we delete $c_i$, add the edge $z_iw$ and mark it in place of $c_iz_i$. This edge was absent from $J$, as $c_i$ was the only neighbour of $z_i$ in $D_i$. Let $J^*$ be the resulting graph. No suppressed vertex is a root, since $ab\in E(J)$. Each suppressed $c_i$ has just one neighbour in $D_i$ and none in $D_i'\cup\{z_j\}$. Two suppressed vertices are not adjacent, as otherwise they would form a component of their part that does not contain its root. Hence the vertices of $A_0$ and of $B_0$ that remain in $J^*$ still induce connected subgraphs containing $a$ and $b$, all edges of $J$ between $A_0$ and $B_0$ are present in $J^*$, and each $z_i$ still has at least two neighbours in $D_i'$.

\Needspace*{7\baselineskip}
\begin{claim}\label{cl:marked-cycle}
The three marked edges of $J^*$ lie on a common cycle.
\end{claim}
\begin{proof}
If the three marked edges had a common end, it would be a root $s\in\{a,b\}$, and for each $i$ it would be either $c_i$ or the neighbour in $D_i$ of the suppressed vertex $c_i$. Then $L_1$ and $L_2$ would be blocks of the part rooted at $s$. Deleting $s$ from this part would leave a component with vertex set $I_i$ or $I_i\cup\{c_i\}$ for each $i$, and these two components would be distinct. This contradicts~\textup{(i)}.

Let $S\subseteq V(J^*)$ with $|S|\le 2$. Every path of $J-S$ between vertices of $J^*$ gives a path of $J^*-S$ by omitting the suppressed vertices. Thus Claim~\ref{cl:cuts-J} implies that $J^*$ is $2$-connected and that every vertex cut of size two in $J^*$ has the form $\{z_i,w\}$. If $w\in D_i$, then by the same claim all vertices of $J-\{z_i,w\}$ except $c_i$ lie in one component. Hence the only neighbours of $c_i$ in $J$ are $z_i,w$. Suppressing $c_i$ leaves $J^*-\{z_i,w\}$ connected. Therefore $w\in D_i'$.

Consider such a cut, and let $K$ be the component of $J^*-\{z_i,w\}$ containing the vertices of $D_i$ that remain in $J^*$. Then $K$ contains the root of $D_i$ and the end other than $z_i$ of the marked edge at $z_i$. It also contains $z_j$. Indeed, if $D_j=D_i$, the marked edge at $z_j$ joins it to a vertex of $D_i$ even if $c_j$ was suppressed. Otherwise $z_j$ still has at least two neighbours in $D_i$. Thus each of the three marked edges has an end in $K$. In a proper separation $(J_1,J_2)$ of $J^*$ with $V(J_1)\cap V(J_2)=\{z_i,w\}$, the component $K$ lies on one side, and every edge with an end in $K$ belongs to that side. Consequently one side contains all three marked edges and the other contains none.

Finally, deleting the three marked edges leaves $J^*$ connected. Indeed, the surviving vertices of each of $A_0,B_0$ still induce a connected subgraph, an edge other than $ab$ joins these subgraphs by~\textup{(iii)}, and each $z_i$ has a neighbour in $D_i'$. Lemma~\ref{le:lovasz} now gives the desired cycle.
\end{proof}

Restoring the suppressed vertices on the cycle given by Claim~\ref{cl:marked-cycle} yields a cycle $C$ of $J$ through $ab$, $c_1z_1$ and $c_2z_2$.

For each $i$, the edge of $C$ at $z_i$ other than $c_iz_i$ joins $z_i$ to a vertex $y_i\in D_i'$. It arises from an edge $x_iy_i$ of $G$ with $x_i\in I_i$. Replace the segment $c_iz_iy_i$ of $C$ by a path $P_i$ from $c_i$ to $x_i$ in $L_i$ followed by $x_iy_i$. The only vertex of $L_i$ in $J$ is $c_i$, so this gives a cycle of $H$ through $ab$, and deleting $ab$ gives an $a$--$b$ path $P$ in $G$. The paths $P_1,P_2$ can be chosen independently of each other, even if $c_1=c_2$, and $P$ has the required properties.
\end{proof}

For blocks on opposite sides, we need no restrictions on the edges between the sides. If an edge joins the two interiors, we use the path construction of~\cite{long}. If no such edge exists, Lemma~\ref{le:circle} applies whenever an edge other than $ab$ joins the two sides outside the interiors. In the remaining case we obtain two chains of blocks with a common end. The last assertion of the next lemma will allow us to count an extra vertex in the second chain when we join the two paths.

\Needspace{14\baselineskip}
\begin{lemma}\label{le:opposite}
Let $G$ be a $2$-connected graph, let $a,b$ be distinct vertices of $G$, and suppose that $H=G+ab$ is $3$-connected. Let $A,B$ partition $V(G)$ with $a\in A$ and $b\in B$. Suppose that $G[A]$ and $G[B]$ are connected and regard them as rooted at $a$ and $b$, respectively. Let $L$ be a $2$-connected remote block of $A$ and $M$ a $2$-connected remote block of $B$, with attachments $c,e$ and interiors $I,K$, respectively. Then at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G$ contains an $a$--$b$ path that meets each of $L$ and $M$ in a subpath joining its attachment to a vertex of its interior. These two disjoint subpaths can be replaced independently by arbitrary paths in $L$ and $M$ with the same ends.
\item We have $c\ne a$ and $e\ne b$, and the graph obtained from $G-e$ by deleting the edge $ab$ if it is present is the union of a chain of blocks $D_1$ from $a$ to $c$ and a chain of blocks $D_2$ from $c$ to $b$ that have only the vertex $c$ in common. Each chain has an internal vertex, and every internal vertex $v$ of a chain $D\in\{D_1,D_2\}$ satisfies $d_D(v)\ge d_G(v)-1$. Moreover, $L\subseteq D_2$, and $D_2$ contains a path from $b$ to a vertex of $I$ that meets $L$ only in its last vertex.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose first that an edge $xy$ joins $I$ to $K$, with $x\in I$ and $y\in K$. Join $a$ to $c$ in $A-I$, traverse $L$ from $c$ to $x$, use the edge $xy$, traverse $M$ from $y$ to $e$, and join $e$ to $b$ in $B-K$. The first and the last of these paths exist by Lemma~\ref{le:remote}\textup{(ii)}, and we obtain~\textup{(i)}.

Suppose now that no edge joins $I$ to $K$, and let $A_0=A-I$ and $B_0=B-K$. If some edge other than $ab$ joins $A_0$ to $B_0$, then Lemma~\ref{le:circle} applies with $L_1=L$ and $L_2=M$, and its conclusion gives~\textup{(i)}. Suppose that there is no such edge. The external neighbours of $I$ in $H$ are $c$ and vertices of $B_0$, and those of $K$ are $e$ and vertices of $A_0$. If $c=a$ or $e=b$, then no path of $H-\{c,e\}$ leads from $I$ to $K$, as such a path would contain an edge between $A_0-c$ and $B_0-e$, and the only possible such edge is $ab$. This contradicts the $3$-connectivity of $H$, so $c\ne a$ and $e\ne b$.

Let $G'$ be obtained from $G-e$ by deleting the edge $ab$ if it is present, and consider the sets
\[
  D_1=A_0\cup K,\qquad D_2=(B_0-e)\cup I\cup\{c\}.
\]
Their union is $V(G')$ and their intersection is $\{c\}$. In $H-e$, the only vertices of $D_1$ that can have neighbours outside $D_1$ are $a$ and $c$, and the only such vertices of $D_2$ are $c$ and $b$. Since $K\subseteq D_1\setminus\{a,c\}$ and $I\subseteq D_2\setminus\{c,b\}$, both sets have at least three vertices. The graph $H-e$ is $2$-connected, and it induces the same subgraphs on $D_1$ and on $D_2$ as $G'$. Hence Lemma~\ref{le:chain} shows that $G'[D_1]$ is a chain of blocks from $a$ to $c$ and that $G'[D_2]$ is a chain of blocks from $c$ to $b$. No edge of $G'$ joins $D_1-c$ to $D_2-c$, so $G'$ is the union of the two chains. An internal vertex of either chain is distinct from $a,b$ and has all its neighbours in $G$ inside the chain, except possibly $e$. Finally, $L\subseteq D_2$, and $c$ has no neighbour in $B_0-e$. Hence every $b$--$c$ path in $D_2$ meets $I$, and its initial segment up to its first vertex in $I$ meets $L$ only in its last vertex. This gives~\textup{(ii)}.
\end{proof}

\Needspace{7\baselineskip}
We now use the two remote blocks on opposite sides to settle the case $d=4$.

\begin{lemma}\label{le:four}
Let $a,b$ be distinct vertices of a $2$-connected subgraph $G$ of $H(m,3)$. If every vertex of $G$ other than $a,b$ has degree at least four, then $G$ contains an $a$--$b$ path on at least $F_4$ vertices, where~$F_4=9$~by~\eqref{eq:bound}.
\end{lemma}
\begin{proof}
Let $(G,a,b)$ be a counterexample to $P_4$ of minimum order, so that $H=G+ab$ is $3$-connected by Lemma~\ref{le:min}. We first choose a coordinate in which $a$ and $b$ differ such that at least one root has a neighbour in its own layer. If the roots differ in at least two coordinates, this is possible, since for a vertex with a neighbour there is at most one coordinate for which it has no neighbour in its own layer. If the roots differ in only one coordinate, then a root without a neighbour in its own layer would have all its neighbours on the coordinate line through $a$ and $b$, so it would have degree at most two in $H$.

By symmetry we may assume that the layer component $X$ of $a$ has at least two vertices. Let $B$ be the component of $G-X$ containing $b$ and let $A=V(G)\setminus B$. Every component of $G-X$ other than $B$ has a neighbour in $X$, so $A$ is connected. By Lemma~\ref{le:local}\textup{(iii)}, $b$ has at most one neighbour in $X$, so $B$ has at least two vertices. All edges between $A$ and $B$ join $X$ to $B$. By Lemma~\ref{le:local}\textup{(iii)} again, every vertex of $X$ has at most two neighbours in $B$, and every vertex of $B$ has at most one neighbour in $X$. Hence every vertex of $A$ other than $a$ has degree at least two in $A$, and every vertex of $B$ other than $b$ has degree at least three in $B$.

Regard $A$ and $B$ as rooted at $a$ and $b$. By Lemma~\ref{le:remote}\textup{(i)}, there are remote blocks $L$ of $A$ and $M$ of $B$, and they are $2$-connected. We apply Lemma~\ref{le:opposite}. In case~\textup{(i)} we choose a subpath on at least $F_2=3$ vertices in $L$ by $P_2$ and a subpath on at least $F_3=6$ vertices in $M$ by $P_3$. The latter is possible, as every vertex in the interior of $M$ has degree at least three in $M$. The resulting $a$--$b$ path has at least $9=F_4$ vertices. In case~\textup{(ii)} every internal vertex of either chain has degree at least three in its chain. Hence each chain contains a $2$-connected block, and by $P_3$ the ends of each chain are joined in it by a path on at least six vertices. The two paths share only the vertex $c$, so their union is an $a$--$b$ path on at least $11$ vertices. Both cases contradict the choice of $G$.
\end{proof}

For larger $d$ we shall sometimes delete a root that lies on a triangle and use one of its neighbours as a new root. The other neighbour may then have degree one less than required. For even degrees this costs at most one vertex on the path, which we recover by restoring the original root.

\begin{lemma}\label{le:extra}
Let $k\ge 2$ be even and assume $P_j$ for $1\le j\le k$. Let $Q$ be a $2$-connected subgraph of $H(m,3)$ with roots $s,t$. Let $z\in V(Q)\setminus\{s,t\}$ be adjacent to $s$, and suppose that the third vertex of the coordinate line through $s,z$ is absent from $Q$. If $d_Q(z)\ge k-1$ and $d_Q(v)\ge k$ for every $v\in V(Q)\setminus\{s,t,z\}$, then $Q$ contains an $s$--$t$ path on at least $F_k-1$ vertices, where $F_k$ is defined by~\eqref{eq:bound}.
\end{lemma}
\begin{proof}
We use induction on $k$. For $k=2$ any $s$--$t$ path has at least $2=F_2-1$ vertices. Let $k\ge 4$, suppose that the lemma holds for $k-2$, and let $(Q,s,t,z)$ be a counterexample for $k$ of minimum order. We shall split $Q$ along a coordinate in which $s$ and $z$ agree. Losing one vertex is affordable when two paths are combined, since by~\eqref{eq:bound} we have
\begin{equation}\label{eq:even}
  F_{k-2}+F_{k-1}=F_k\qquad\text{for even }k\ge 2.
\end{equation}

\Needspace*{5\baselineskip}
\begin{claim}\label{cl:extra-connected}
The graph $J=Q+st$ is $3$-connected.
\end{claim}
\begin{proof}
Since $Q$ is $2$-connected and $d_Q(z)\ge 3$, $J$ is $2$-connected and has at least four vertices. Suppose that $\{u,v\}$ is a vertex cut of $J$. Since $st\in E(J)$, some component $D$ of $J-\{u,v\}$ contains neither root. All external neighbours of $D$ in $Q$ lie in $\{u,v\}$, so Lemma~\ref{le:chain} shows that $Q[D\cup\{u,v\}]$ is a chain of blocks from $u$ to $v$. Each vertex of $D$ retains all its neighbours in the chain and thus has degree at least $k-1\ge 3$ there.

Since $J-\{u,v\}$ has a component other than $D$, the graph $Q-D$ has at least three vertices. By Lemma~\ref{le:chain}\textup{(i)}, $(Q-D)+uv$ is $2$-connected, so Lemma~\ref{le:two}\textup{(ii)} gives an $s$--$t$ path through $uv$ in this graph. To obtain a contradiction, it suffices to replace $uv$ on this path by a $u$--$v$ path on at least $F_k-1$ vertices in the chain.

The chain contains a $2$-connected block. If $z\notin D$ or $z$ is a cut vertex of the chain, then every vertex of such a block other than its terminals has degree at least $k$ in the block, and $P_k$ gives a path on at least $F_k$ vertices between its terminals.

Otherwise $z$ lies in a unique block $Q'$ of the chain and is not a terminal of $Q'$. Since $s\notin D$ is adjacent to $z$, we may assume $u=s$. Then $Q'$ contains $s$ and all the neighbours of $z$, so it is $2$-connected. Each vertex of $Q'$ other than its terminals lies in $D$ and has the same degree in $Q'$ as in $Q$. Thus $z$ has degree at least $k-1$ in $Q'$ and every other nonterminal vertex has degree at least $k$. The third vertex of the coordinate line through $s,z$ is absent from $Q'$. Since $Q'$ misses every component of $J-\{u,v\}$ other than $D$, it has smaller order than $Q$. By the minimality of $Q$, the block $Q'$ contains a path on at least $F_k-1$ vertices from $s$ to its other terminal. In both cases the path found extends along the chain to the required $u$--$v$ path.
\end{proof}

Since $t$ is distinct from $s,z$ and from the third vertex of the coordinate line through $s,z$, there is a coordinate in which $s$ and $z$ agree and $t$ differs from them. Fix such a coordinate. Let $X$ be the layer component of $Q$ containing $s$ and $z$, let $B$ be the component of $Q-X$ containing $t$, and let $A=V(Q)\setminus B$. Since $X$ contains $s,z$ and every component of $Q-X$ has a neighbour in $X$, the set $A$ is connected and has at least two vertices. Every edge between $A$ and $B$ joins $X$ to $B$. By Lemma~\ref{le:local}\textup{(iii)}, each vertex of $B$ has at most one neighbour in $X$, and each vertex of $X$ has at most two neighbours in $B$. In particular, $B$ has at least two vertices since $d_Q(t)\ge 2$. Thus every vertex of $B$ other than $t$ has degree at least $k-1$ in $B$, every vertex of $A$ other than $s,z$ has degree at least $k-2$ in $A$, and $d_A(z)\ge k-3$.

Regard $A$ and $B$ as rooted at $s$ and $t$, and let $M$ be a remote block of $B$, with attachment $e$ and interior $K$. It is $2$-connected by Lemma~\ref{le:remote}\textup{(i)}, and by $P_{k-1}$ it contains a path on at least $F_{k-1}$ vertices from $e$ to any vertex of $K$. In $A$, however, the degree bound at $z$ does not rule out a bridge.

\begin{claim}\label{cl:extra-block}
The graph $A$ has a $2$-connected remote block $L$ whose attachment is joined in $L$ to every vertex of its interior by a path on at least $F_{k-2}-1$ vertices, where $F_{k-2}$ is defined by~\eqref{eq:bound}.
\end{claim}
\begin{proof}
Suppose first that no remote block of $A$ is $2$-connected. A remote block of $A$ is then a bridge, and the vertex in its interior has degree one in $A$. This vertex must be $z$, and $k=4$. As $z$ is adjacent to $s$, the bridge is $sz$. If $A$ had a further vertex, then $A-s$ would have a component other than $\{z\}$, which would contain the interior of a remote block of $A$ by Lemma~\ref{le:remote}\textup{(iii)}. This block would be a bridge whose interior vertex is not $z$, which is impossible. Thus $A=\{s,z\}$. By Claim~\ref{cl:extra-connected}, some vertex $y\in K$ is adjacent to $z$, since otherwise $\{s,e\}$ would separate $K$ from $z$ in $J$. Start with the edge $sz$, continue to $y$, traverse $M$ from $y$ to $e$ on at least $F_3$ vertices and continue to $t$ in $B-K$. This $s$--$t$ path has at least $2+F_3=8=F_4-1$ vertices, a contradiction.

Thus $A$ has a $2$-connected remote block $L$. Let $c$ be its attachment, let $I$ be its interior and fix $x\in I$. If $z\notin I$ or $z=x$, every vertex of $L$ other than $c,x$ has degree at least $k-2$ in $L$, so $P_{k-2}$ gives a $c$--$x$ path on at least $F_{k-2}$ vertices. Otherwise $c=s$, since $s\notin I$ is adjacent to $z$. Now $d_L(z)\ge k-3$ and the third vertex of the coordinate line through $s,z$ is absent from $L$. The induction hypothesis with $k-2$ in place of $k$ and roots $s,x$ gives a path on at least $F_{k-2}-1$ vertices.
\end{proof}

Choose $L$ as in Claim~\ref{cl:extra-block}. By Claim~\ref{cl:extra-connected}, Lemma~\ref{le:opposite} applies to $Q$ with roots $s,t$ and blocks $L,M$. In case~\textup{(i)}, choose a subpath on at least $F_{k-2}-1$ vertices in $L$ and one on at least $F_{k-1}$ vertices in $M$. By~\eqref{eq:even}, the resulting $s$--$t$ path has at least $F_{k-2}-1+F_{k-1}=F_k-1$ vertices, a contradiction.

In case~\textup{(ii)}, every internal vertex of either chain has degree at least $k-1$ in that chain, except possibly $z$, whose degree there is at least $k-2$ if it is internal. Choose a chain in which $z$ is not internal. This is possible since the chains meet only at their common end. Since the chosen chain contains a $2$-connected block, $P_{k-1}$ gives a path on at least $F_{k-1}$ vertices between the ends of the chain.

The other chain contains a path on at least $F_{k-2}$ vertices between its ends. If it has a $2$-connected block, this follows from $P_{k-2}$. Otherwise it is a path with an internal vertex of degree two, so $k=4$ and it has at least $3=F_2$ vertices. Joining the two paths at the common end gives an $s$--$t$ path on at least $F_{k-2}+F_{k-1}-1=F_k-1$ vertices by~\eqref{eq:even}, a contradiction.
\end{proof}

\Needspace{10\baselineskip}
Using Lemma~\ref{le:two}\textup{(iii)}, we can delete a root of degree two that lies on a triangle and then apply Lemma~\ref{le:extra} with a new root.

\begin{corollary}\label{co:triangle}
Let $k\ge 4$ be an integer and assume $P_j$ for $1\le j\le k$. Let $D$ be a $2$-connected subgraph of $H(m,3)$ with roots $s,t$. Suppose that the only neighbours of $s$ are $h,v$ and that $hv$ is an edge. Assume that $d_D(w)\ge k$ for every $w\in V(D)\setminus\{s,t,h\}$ and that $d_D(h)\ge k-1$ if $h\ne t$. Then $D$ contains an $s$--$t$ path on at least $F_{k+1}-F_k$ vertices, where $F_k$ and $F_{k+1}$ are defined by~\eqref{eq:bound}.
\end{corollary}
\begin{proof}
The required number of vertices, $F_{k+1}-F_k$, equals $F_{k-1}$ if $k$ is odd and $F_k$ if $k$ is even. For odd $k$ the assertion therefore follows from $P_{k-1}$. Let $k$ be even. If $t=h$, we apply $P_k$ to $D$. Suppose that $t\ne h$. Then $d_D(h)\ge k-1\ge 3$, so $D-s$ has at least three vertices, and it is $2$-connected by Lemma~\ref{le:two}\textup{(iii)}. It suffices to find an $h$--$t$ path on at least $F_k-1$ vertices in $D-s$, since we can then add the edge $sh$. If $t=v$, such a path exists by $P_k$, as every vertex of $D-s$ other than $h,v$ has the same degree in $D-s$ as in $D$. If $t\ne v$, then $v$ has degree at least $k-1$ in $D-s$ and every vertex other than $h,t,v$ has degree at least $k$. Moreover, $s,h,v$ form a coordinate line by Lemma~\ref{le:local}\textup{(ii)}, so the third vertex of the coordinate line through $h,v$ is absent from $D-s$. Hence Lemma~\ref{le:extra}, applied to $D-s$ with roots $h,t$ and with $v$ in the role of $z$, gives the required path.
\end{proof}

\Needspace{12\baselineskip}
\section{Proof of Theorem~\ref{th:root}}\label{sec:split}

We prove $P_d$ by induction on $d$. Lemmas~\ref{le:small}, \ref{le:base} and~\ref{le:four} give $P_d$ for $d\le 4$. Let $d\ge 5$, assume $P_j$ for all $j<d$, and suppose that $P_d$ fails. Throughout this section $(G,a,b)$ is a counterexample to $P_d$ of minimum order, and
\[
  H=G+ab,\qquad q=F_{d-2},\qquad r=F_{d-1},\qquad \lambda=F_d-r.
\]
By Lemma~\ref{le:min}, $H$ is $3$-connected. It follows from~\eqref{eq:bound} that $3q=F_d\le 2r$ and that $\lambda$ equals $r$ for odd $d$ and $q$ for even $d$. In particular, $\lambda\le r$. Since $G$ has no $a$--$b$ path on at least $F_d$ vertices, every construction of such a path below yields a contradiction. We shall not always repeat this.

The proof is organised as follows. We choose two disjoint connected sets $X\ni a$ and $Y\ni b$ such that all edges leaving them change one fixed coordinate, and we study how the components of $G-(X\cup Y)$ are attached to $X$ and $Y$ (see Lemmas~\ref{le:sides}, \ref{le:same} and~\ref{le:contact}). By assigning these components to the two sets in a suitable way, we obtain a partition of $V(G)$ into three connected sets $A,U,B$ with $a\in A$ and $b\in B$ in which every vertex other than the roots keeps all but at most two of its neighbours (see Lemmas~\ref{le:good}, \ref{sec:move} and~\ref{le:inherit}). Finally we show that $U$ is $2$-connected (see Lemma~\ref{le:cut}) and join paths obtained by induction in $A$, $U$ and $B$.

We begin with an observation on sets with only three external neighbours, which will be used twice.

\begin{lemma}\label{le:boundary}
Let $D\subseteq V(G)\setminus\{a,b\}$ be a nonempty set that induces a connected subgraph. Suppose that all external neighbours of $D$ in $H$ belong to a set $\{u_1,u_2,u_3\}$ and that some vertex of $H$ lies outside $D\cup\{u_1,u_2,u_3\}$. Then $u_1,u_2,u_3$ are distinct, each of them has a neighbour in $D$, and any two of them are joined in $G$ by a path on at least $r$ vertices with all its internal vertices in $D$.
\end{lemma}
\begin{proof}
Since $H$ is $3$-connected, the set $D$ has at least three external neighbours in $H$, which gives the first two assertions. For the last one it suffices by symmetry to consider $u_1$ and $u_2$. The graph $H-u_3$ is $2$-connected, and $u_1,u_2$ are the only external neighbours of $D$ in it. Let $D'$ be obtained from $G[D\cup\{u_1,u_2\}]$ by deleting the edge $u_1u_2$ if it is present. Then $D'+u_1u_2$ is obtained from the subgraph of $H-u_3$ induced by $D\cup\{u_1,u_2\}$ by adding the edge $u_1u_2$ if it is absent, so it is $2$-connected by Lemma~\ref{le:chain}\textup{(i)}. By Lemma~\ref{le:chain}\textup{(ii)}, $D'$ is a chain of blocks from $u_1$ to $u_2$. Its internal vertices are the vertices of $D$. Each of them has degree at least $d$ in $G$ and at most one neighbour outside $D'$, namely $u_3$, so its degree in $D'$ is at least $d-1$. Hence the chain has a $2$-connected block, and $P_{d-1}$ gives a path on at least $r$ vertices between its terminals. This path extends along the chain to a $u_1$--$u_2$ path in $D'$, which has the required properties.
\end{proof}

We now choose a coordinate and the sets $X$ and $Y$. We say that a root is \emph{isolated} for a coordinate if it has no neighbour in its own layer with respect to this coordinate. Suppose that for some coordinate in which $a$ and $b$ differ, neither root is isolated. In this \emph{ordinary case} we fix such a coordinate and let $X,Y$ be the layer components of $a,b$, respectively.

Suppose now that a root $s$ is isolated for a coordinate in which it differs from the other root $t$. Then all neighbours of $s$ lie on its coordinate line in this direction. Since $G$ is $2$-connected, the neighbours of $s$ are precisely the other two vertices $u,w$ of this line. Neither of them is $t$, as $d_H(s)\ge 3$. We claim that $uw\in E(G)$. Suppose not. Since $u,w$ lie on the same coordinate line, $uw\in E(H(m,3))$, so $G'=(G-s)+uw$ is a subgraph of $H(m,3)$. The graph $G-s=H-s$ is $2$-connected, and hence so is $G'$. The edge $uw$ restores the degrees of both neighbours of $s$. In particular, $d_{G'}(w)=d_G(w)\ge d$, so $G'$ satisfies the degree condition for $P_d$ with roots $u,t$. By the minimality of $G$, there is a $u$--$t$ path on at least $F_d$ vertices in $G'$. If it contains $uw$, then $uw$ is its first edge, and replacing $u$ by $s$ gives an $s$--$t$ path in $G$ with the same number of vertices. Otherwise we add the edge $su$ at its beginning. In both cases we obtain a contradiction, which proves the claim. In particular $s$ and $t$ differ in at least two coordinates, as $t$ does not lie on the coordinate line through $s,u,w$.

Each root has a neighbour and is therefore isolated for at most one coordinate. Hence, if the ordinary case does not occur, then $a$ and $b$ differ in exactly two coordinates, and each root is isolated for one of these, a different one for each root. After permuting the coordinates and renaming the values in each coordinate, we may assume that
\[
  a=(0,1),\qquad h=(0,0),\qquad v=(0,2),\qquad b=(1,0),\qquad p=(2,0),
\]
where we omit the remaining coordinates, in which these five vertices agree, and that $a$ is isolated for the second coordinate and $b$ for the first. By the claim above, $ahv$ and $bhp$ are triangles of $G$, and each root has degree two. In this \emph{exceptional case} we choose the first coordinate. Let $X$ be the layer component of $a$, and let $Y$ consist of $b$ together with the layer component of $p$. Thus $a,h,v\in X$, and $p$ is the only neighbour of $b$ in $Y$.

In both cases we refer to the coordinate fixed above as the \emph{chosen} coordinate, and layers and layer components are taken with respect to it. Let $T=G-(X\cup Y)$.

\Needspace{8\baselineskip}
\begin{lemma}\label{le:sides}
The sets $X$ and $Y$ are disjoint, induce connected subgraphs and have at least two vertices each. Moreover, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The two ends of every edge between $T$ and $X\cup Y$ differ only in the chosen coordinate. The ends in $X$ of these edges lie in one layer, and their ends in $Y$ lie in another layer.
\item Every vertex of $T$ has at most one neighbour in $X$ and at most one neighbour in $Y$, and hence degree at least $d-2$ in $T$.
\item Every vertex of $Y$ has at most one neighbour in $X$. Every vertex of $X$ has at most one neighbour in $Y$, except that in the exceptional case $h$ is adjacent to both $b$ and $p$. In the exceptional case neither $h$ nor $b$ has a neighbour in $T$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the ordinary case $X$ and $Y$ are layer components in distinct layers, and each has at least two vertices by the choice of the coordinate. In the exceptional case $X$ is a layer component containing $a,h,v$, the set $Y-b$ is a layer component in the layer of $p$, which is not the layer of $a$, and $b$ is adjacent to $p$. This proves the first assertion. In the exceptional case the neighbours of $b$ are $h$ and $p$, and the only neighbours of $h$ outside $X$ are $b$ and $p$, by Lemma~\ref{le:local}\textup{(iii)}. Hence neither $h$ nor $b$ has a neighbour in $T$, and all edges between $T$ and $Y$ have their ends in the layer component $Y-b$. Now all three statements follow from Lemma~\ref{le:local}\textup{(iii)}, applied to the layer components $X$ and $Y$ or $Y-b$. For the degree bound in~\textup{(ii)}, note that the vertices of $T$ are not roots and that all external neighbours of a component of $T$ lie in $X\cup Y$.
\end{proof}

To study how a component of $T$ meets $X$ and $Y$, we first describe the blocks of a set that contains exactly one root and remains connected after this root is deleted.

\Needspace*{10\baselineskip}
\begin{lemma}\label{le:same}
Let $\{s,t\}=\{a,b\}$ and let $D\subseteq V(G)$ with $s\in D$ and $t\notin D$. Suppose that $D$, $D-s$ and $G-D$ are nonempty and induce connected subgraphs, and that $d_D(x)\ge d-1$ for every $x\in D-s$. Then one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $D$ is $2$-connected.
\item $D-s$ is $2$-connected and $s$ has a unique neighbour in $D$.
\item $D$ consists of a triangle $sc_1c_2$ and two $2$-connected end blocks with attachments $c_1$ and $c_2$, and no edge other than $st$ joins this triangle to $G-D$.
\end{enumerate}
In the exceptional case, suppose that $s=a$, that $a,h,v\in D$ and that $b,p\notin D$. Then the degree condition at $h$ may be weakened to $d_D(h)\ge d-2$, and~\textup{(i)} holds.
\end{lemma}
\begin{proof}
Suppose that $D$ is not $2$-connected. Then $D$ has a cut vertex, as it is connected and, by the degree condition, has more than two vertices. As $D-s$ is connected, this cut vertex is not $s$, so $D$ has more than one block and $s$ lies in exactly one of them. We regard $D$ as rooted at $s$. Let $L$ be a remote block of $D$, with attachment $c$ and interior $I$. Under the weaker hypothesis $h$ lies in the block containing $a$, which is not remote, so $h\notin I$. Thus in both situations every vertex of $I$ has degree at least $d-1$ in $L$, the block $L$ is $2$-connected, and by $P_{d-1}$ it contains a path on at least $r$ vertices from $c$ to any vertex of $I$. Moreover, $I$ has a neighbour in $G-D$, as otherwise $c$ would be a cut vertex of $G$.

\begin{claim}\label{cl:short-approach}
For every remote block $L$ of $D$ with attachment $c$ and interior $I$, every $s$--$c$ path in $D-I$ has fewer than $\lambda$ vertices.
\end{claim}
\begin{proof}
Suppose that such a path has at least $\lambda$ vertices. Extend it from $c$ through $L$ on at least $r$ vertices to a vertex of $I$ with a neighbour in $G-D$, and then through $G-D$ to $t$. Only $c$ is counted twice, and $t$ lies outside $D$. Thus the resulting $s$--$t$ path has at least $\lambda+r=F_d$ vertices, a contradiction.
\end{proof}

We distinguish two cases according to the number of remote blocks of $D$.

\textbf{Case 1.} $D$ has at least two remote blocks. Let $L_1,L_2$ be two of them, with attachments $c_1,c_2$ and interiors $I_1,I_2$, and let $D_0=D-(I_1\cup I_2)$. No edge joins $I_1$ to $I_2$. Suppose that some edge other than $st$ joins $D_0$ to $G-D$. Then Lemma~\ref{le:circle} applies to the partition of $V(G)$ into $D$ and $V(G)\setminus D$. It gives an $s$--$t$ path whose subpaths in $L_1$ and $L_2$ can each be chosen to have at least $r$ vertices. These subpaths have at most one vertex in common, and $t$ lies on neither of them, so the path has at least $2r\ge F_d$ vertices, a contradiction. Under the weaker hypothesis $hb$ is an edge of this kind, so Case~1 does not occur there.

Thus $st$ is the only possible edge between $D_0$ and $G-D$. Suppose that $D_0-\{s,c_1,c_2\}$ is nonempty, and let $C$ be one of its components. All external neighbours of $C$ in $H$ lie in $\{s,c_1,c_2\}$, and $I_1$ lies outside $C\cup\{s,c_1,c_2\}$. By Lemma~\ref{le:boundary}, there is an $s$--$c_1$ path on at least $r$ vertices in $G$ with all internal vertices in $C$. This path lies in $D-I_1$, contrary to Claim~\ref{cl:short-approach} since $r\ge\lambda$.

Hence $D_0=\{s,c_1,c_2\}$. Neither $c_1$ nor $c_2$ equals $s$, as $D-s$ is connected. The only possible neighbours of $s$ in $H$ are $c_1,c_2$ and $t$. As $d_H(s)\ge 3$, the vertices $c_1,c_2$ are distinct and both are adjacent to $s$. Finally $c_1c_2\in E(G)$, since $D-s$ is connected. This is~\textup{(iii)}.

\textbf{Case 2.} $D$ has exactly one remote block $L$, with attachment $c$ and interior $I$. Every end block other than $L$ contains $s$ in its interior, so the block tree of $D$ is a path from the block $S$ containing $s$ to $L$. Let $c'$ be the cut vertex of $D$ in $S$.

Suppose first that $S$ is $2$-connected. Every vertex of $S$ other than $c'$ has the same degree in $S$ as in $D$. Hence $S$ contains a $c'$--$s$ path on at least $r$ vertices by $P_{d-1}$ under the original hypothesis. Under the weaker hypothesis $S$ contains $h$ and $v$, and Corollary~\ref{co:triangle} with $k=d-1$ gives a $c'$--$a$ path on at least $\lambda$ vertices in $S$. If $c'\ne c$, extend the path from $c'$ through the intervening blocks to $c$. This gives an $s$--$c$ path on at least $\lambda$ vertices in $D-I$, contrary to Claim~\ref{cl:short-approach}.

Thus $S$ is a bridge $su$. In particular the weaker hypothesis is excluded, as $a$ has two neighbours in $D$ there. Every vertex of $D-s$ has degree at least $d-1$ in $D-s$, except that $u$ has degree at least $d-2\ge 3$. If $D-s$ is $2$-connected, then~\textup{(ii)} holds. Otherwise the block tree of $D-s$ is a path from a block $S'$ containing $u$ to $L$, the vertex $u$ is not a cut vertex of $D-s$, and $S'$ is $2$-connected, as $D-s$ has no vertex of degree one. Let $c''$ be the cut vertex of $D-s$ in $S'$. By $P_{d-1}$ there is a $c''$--$u$ path on at least $r$ vertices in $S'$. Starting with $su$, follow this path from $u$ to $c''$ and continue along the blocks to $c$. The resulting $s$--$c$ path in $D-I$ has at least $r+1$ vertices, again contradicting Claim~\ref{cl:short-approach}.
\end{proof}

A component $U$ of $T$ will be called \emph{shared} if it has a neighbour in $X-a$ and a neighbour in $Y-b$. Requiring neighbours other than the roots allows us to apply Lemma~\ref{le:same} on each side.

\Needspace{8\baselineskip}
\begin{lemma}\label{le:contact}
Let $U$ be a shared component of $T$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $U$ has at least two external neighbours in $X$ and at least two in $Y$.
\item For every $u\in U$, each component of $U-u$ has a neighbour in $X$ and a neighbour in $Y$.
\end{enumerate}
In particular, at least two vertices of $U$ have a neighbour in $X$, and at least two have a neighbour in $Y$. If $U$ has a cut vertex, then the interior of every end block of $U$ has a neighbour in $X$ and a neighbour in $Y$.
\end{lemma}
\begin{proof}
Let $(Z,s,W,t)$ be either $(X,a,Y,b)$ or $(Y,b,X,a)$. Let $C$ be the component of $G-(W\cup\{s\})$ containing $U$, and let $D=C\cup\{s\}$. The following observation about the cut vertices of $D$ will give both assertions.

\begin{claim}\label{cl:contact-cut}
Every cut vertex $e$ of $D$ lies in $Z$. For each component $R$ of $D-e$ not containing $s$, the vertex $e$ has at most two neighbours in $G-R$.
\end{claim}
\begin{proof}
As $U$ is shared, it has a neighbour in $Z-s$. A path from this neighbour to $s$ in $Z$ shows that $C$ contains a neighbour of $s$ in $Z$. Thus $D$ and $D-s=C$ are connected. Every component of $G-(W\cup\{s\})$ other than $C$ has a neighbour in $W$, as $G-s$ is connected. Hence $G-D$ is connected. It contains $t$.

We now verify the degree condition of Lemma~\ref{le:same}. The neighbours outside $D$ of a vertex of $C$ lie in $W$. By Lemma~\ref{le:sides}, a vertex of $C$ has at most one neighbour in $W$, unless it is $h$ and we are in the exceptional case with $s=a$. Thus $d_D(x)\ge d-1$ for every $x\in C$ with this possible exception, where $d_D(h)\ge d-2$. In the exceptional case with $s=a$, the set $X-a$ is connected, as the two neighbours $h,v$ of $a$ are adjacent. Hence $X-a\subseteq C$, so that $a,h,v\in D$, while $b,p\in W$. Therefore Lemma~\ref{le:same} applies to $D$ in all cases.

Let $e$ be a cut vertex of $D$. Since $D-s$ is connected, $e\ne s$. Let $R$ be a component of $D-e$ not containing $s$. In case~\textup{(ii)} of Lemma~\ref{le:same}, the only cut vertex is the unique neighbour of $s$ in $D$, which lies in $Z$. Since $D-s$ is $2$-connected, $R=D-\{s,e\}$. Outside $R$, the only possible neighbours of $e$ are $s$ and vertices of $W$. By Lemma~\ref{le:sides}\textup{(iii)}, $e$ has at most one neighbour in $W$, since in the exceptional case with $s=a$ the graph $D$ is $2$-connected.

In case~\textup{(iii)}, the cut vertices are $c_1,c_2$, and one of them is a neighbour of $s$ in $Z$. Here $s$ has two neighbours in $D$, which rules out $s=b$ in the exceptional case. Hence $Z$ is the layer component of $s$. The triangle $sc_1c_2$ is a coordinate line by Lemma~\ref{le:local}\textup{(ii)}. As two of its vertices lie in the layer of $s$, the whole triangle lies in $Z$. Now $R$ is the interior of the end block attached at $e$, and the only neighbours of $e$ outside $R$ are the other two vertices of the triangle.
\end{proof}

To prove~\textup{(i)}, suppose that $U$ has only one external neighbour $e$ in $Z$. Since $U$ is shared, $e\ne s$. Then $U$ is a component of $D-e$ not containing $s$, so $e$ is a cut vertex of $D$. By Claim~\ref{cl:contact-cut}, $e$ has at most two neighbours outside $U$. Its neighbours in $U$ lie on a single coordinate line through $e$ by Lemma~\ref{le:sides}\textup{(i)}, so there are at most two of them. Thus $d_G(e)\le 4<d$, a contradiction since $e$ is not a root.

For~\textup{(ii)}, let $u\in U$. Since $u\notin Z$, Claim~\ref{cl:contact-cut} implies that $D-u$ is connected. Let $C'$ be a component of $U-u$. All its external neighbours in $D-u$ lie in $Z$, and it has at least one since $s\notin C'$. Applying this to both choices of $(Z,s,W,t)$ proves~\textup{(ii)}.

Finally, $U-u$ is nonempty for every $u\in U$, as $\delta(U)\ge d-2$ by Lemma~\ref{le:sides}\textup{(ii)}. If only one vertex $u$ of $U$ had a neighbour in $X$, then no component of $U-u$ would have one, contrary to~\textup{(ii)}. The same holds for $Y$. If $U$ has a cut vertex, then the interior of an end block of $U$ with attachment $u$ is a component of $U-u$, and the last assertion follows from~\textup{(ii)}.
\end{proof}

We now distribute the components of $T$ between two sides. Every component of $T$ has a neighbour in $X-a$ or in $Y-b$, as $H-\{a,b\}$ is connected. A component with neighbours in only one of these two sets is assigned permanently to the side of that set. Each shared component is assigned to one of the two sides, and this assignment will change in the course of the argument. For a given assignment, let $A$ be the union of $X$ and the components assigned to its side, and let $B$ be the union of $Y$ and the remaining components. We regard $A$ and $B$ as rooted at $a$ and $b$, respectively.

\Needspace*{5\baselineskip}
Both sides are connected. As $X$ and $Y$ are unions of layer components, so is every component of $T$, and hence so is each side. Here $\{b\}$ is a layer component in the exceptional case. By Lemma~\ref{le:local}\textup{(iii)}, every vertex has at most two neighbours outside its own side. Thus every vertex other than a root has degree at least $d-2\ge 3$ in its own side, and every remote block of a side is $2$-connected by Lemma~\ref{le:remote}\textup{(i)}.

A remote block of a side is \emph{good} if every vertex in its interior has degree at least $d-1$ in the block. In the exceptional case we relax this condition for the side $A$ and require only degree at least $d-2$ at $h$. A remote block that is not good is \emph{weak}. A vertex in the interior of a weak block is \emph{deficient} if it has degree exactly $d-2$ in the block and is not the vertex $h$ just exempted. Every weak block has a deficient vertex, and a deficient vertex has degree exactly $d$ in $G$ and exactly two neighbours outside its side.

Concerning the exemption, recall that in the exceptional case $a$ has only the two neighbours $h$ and $v$, which are adjacent. Hence $A-a$ is connected, the vertex $h$ lies in the unique block of $A$ containing $a$, and $h$ lies in the interior of a remote block of $A$ only if $A$ is $2$-connected.

\begin{lemma}\label{le:good}
For any assignment of the shared components, at most one side has a good remote block.
\end{lemma}
\begin{proof}
Suppose that for some assignment there are good remote blocks $L$ of $A$ and $M$ of $B$, with attachments $c,e$ and interiors $I,K$, respectively. Every vertex of $K$ has degree at least $d-1$ in $M$.

Suppose first that every vertex of $I$ has degree at least $d-1$ in $L$. We apply Lemma~\ref{le:opposite}. In case~\textup{(i)} two applications of $P_{d-1}$ give an $a$--$b$ path on at least $2r\ge F_d$ vertices. In case~\textup{(ii)} every internal vertex of the chain $D_1$ from $a$ to $c$ has degree at least $d-1$ in $D_1$. Hence $D_1$ contains a $2$-connected block and, by $P_{d-1}$, an $a$--$c$ path on at least $r$ vertices. In $D_2$, take a path from $b$ to a vertex $x\in I$ that meets $L$ only in $x$, and extend it by a path on at least $r$ vertices from $x$ to $c$ in $L$, which exists by $P_{d-1}$. The resulting $b$--$c$ path has at least $r+1$ vertices. Together with the $a$--$c$ path it forms an $a$--$b$ path on at least $2r$ vertices, a contradiction.

It remains to consider the exceptional case when $h\in I$ has degree $d-2$ in $L$. Then $A=L$ is $2$-connected and $c=a$. Some vertex $y\in K$ has a neighbour $x\in A$, as otherwise $e$ would be a cut vertex of $G$. Here $x\ne a$, since both neighbours of $a$ lie in $A$. Join $b$ to $e$ in $B-K$, traverse $M$ from $e$ to $y$ on at least $r$ vertices by $P_{d-1}$, and use the edge $yx$. By Corollary~\ref{co:triangle} with $k=d-1$, applied to $A$ with roots $a$ and $x$, there is an $x$--$a$ path on at least $\lambda$ vertices in $A$. Altogether we obtain an $a$--$b$ path on at least $r+\lambda=F_d$ vertices, a contradiction.
\end{proof}

We start with all shared components on the side of $b$ and move them to the side of $a$ one at a time. We stop when the side of $b$ loses its last good block and set aside the component just moved.

\Needspace*{8\baselineskip}
\begin{lemma}\label{sec:move}
There is a partition of $V(G)$ into three sets $A,U,B$ that induce connected subgraphs, where $X\subseteq A$, $Y\subseteq B$ and $U$ is a shared component of $T$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every vertex other than $a,b$ has degree at least $d-2$ in its own part. Every vertex of $U$ has at most one neighbour in $A$ and at most one in $B$.
\item All remote blocks of $A$ and of $B$ are weak. Some remote block of $A$ has a deficient vertex $x$ with a neighbour in $U$.
\item The graph induced by $B\cup U$, rooted at $b$, has a good remote block.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider first the assignment in which all shared components are assigned to $B$. Then no component of $T$ assigned to $A$ has a neighbour in $Y-b$. Hence, by Lemma~\ref{le:sides}, every vertex of $B$ other than $b$ has at most one neighbour in $A$. Thus every such vertex has degree at least $d-1$ in $B$, and all remote blocks of $B$ are good. Similarly, if all shared components are assigned to $A$, then every vertex of $A$ other than $a$ has degree at least $d-1$ in $A$, with the possible exception of $h$, and all remote blocks of $A$ are good. In this assignment $B$ has no good block by Lemma~\ref{le:good}.

Starting from the first assignment, we move shared components from $B$ to $A$ one at a time as follows. Suppose that $B$ has a good block in the current assignment. By Lemma~\ref{le:good}, every remote block of $A$ is weak. Choose a deficient vertex $x$ in one of them. A vertex of a component of $T$ assigned to $A$ has all its neighbours outside $A$ in $Y$, and it has at most one neighbour there, so it is not deficient. Hence $x\in X-a$. By Lemma~\ref{le:sides}\textup{(iii)}, at most one of the two neighbours of $x$ outside $A$ lies in $Y$, as $x\ne h$. Thus at least one of them lies in a component of $T$ currently assigned to $B$. This component has the neighbour $x$ in $X-a$, so it is shared, and we move it to $A$.

\Needspace*{6\baselineskip}
Each move reduces the number of shared components assigned to $B$, and $B$ has a good block in the first assignment but none when all shared components are assigned to $A$. Hence there is a first move after which $B$ has no good block. Let $U$ be the component moved in this step. From now on $A$ denotes the side of $a$ just before this move and $B$ the side of $b$ just after it, so that the move changes the assignment $(A,B\cup U)$ into $(A\cup U,B)$. Before the move $B\cup U$ has a good block, which is~\textup{(iii)}. Moreover, all remote blocks of $A$ are weak, and one of them has a deficient vertex $x$ with a neighbour in $U$. After the move all remote blocks of $B$ are weak. This proves~\textup{(ii)}. The sets $A,U,B$ induce connected subgraphs, and each of them is a union of layer components. Hence every vertex other than $a,b$ has degree at least $d-2$ in its own part by Lemma~\ref{le:local}\textup{(iii)}. All external neighbours of $U$ lie in $X\cup Y$, so the rest of~\textup{(i)} follows from Lemma~\ref{le:sides}\textup{(ii)}.
\end{proof}

\Needspace{10\baselineskip}
By Lemma~\ref{sec:move}, we can fix a partition of $V(G)$ into connected sets $A,U,B$ with $X\subseteq A$, $Y\subseteq B$ and $U$ a shared component of $T$. Every vertex other than $a,b$ has at least $d-2$ neighbours in its own part, and each vertex of $U$ has at most one neighbour in each of $A$ and $B$. All remote blocks of $A$ and $B$ are weak, whereas $B\cup U$, rooted at $b$, has a good remote block. Fix a deficient vertex $x$ in the interior of a remote block of $A$ such that $x$ has a neighbour in $U$. To find a corresponding vertex on the other side, we compare the blocks of $B$ with those of $B\cup U$.

\begin{lemma}\label{le:inherit}
Some remote block $M$ of $B$ has its interior contained in the interior of a good remote block of $B\cup U$. Every deficient vertex of $M$ has a neighbour in $U$.
\end{lemma}
\begin{proof}
By Lemma~\ref{sec:move}\textup{(iii)}, the graph $B\cup U$ has a good remote block. Let $e'$ be its attachment and $I'$ its interior. Then $I'$ is a component of $(B\cup U)-e'$ that does not contain $b$. If $e'\in U$, then every component of $U-e'$ has a neighbour in $B$ by Lemma~\ref{le:contact}\textup{(ii)}, so $(B\cup U)-e'$ is connected and contains $b$, which is impossible. Thus $e'\in B$. Since $U$ is connected, it lies in one component of $(B\cup U)-e'$. If $I'\subseteq U$, then $I'=U$ and $e'$ is the only external neighbour of $U$ in $B$, contrary to Lemma~\ref{le:contact}\textup{(i)}. Hence $I'$ meets $B$, and $I'\cap B$ is a union of components of $B-e'$ that do not contain $b$. By Lemma~\ref{le:remote}\textup{(iii)}, the set $I'$ contains the interior of a remote block $M$ of $B$. A deficient vertex of $M$ has degree $d-2$ in $B$. As it lies in $I'$, it has degree at least $d-1$ in $B\cup U$, since the exemption of $h$ concerns only the side of $a$. Hence it has a neighbour in $U$.
\end{proof}

Next we show that $U$ has no cut vertex. If it had one, then by Lemma~\ref{le:contact} the interior of each end block of $U$ would have neighbours on both sides, and we could use two such blocks to leave $A$ and to enter it again.

\Needspace*{4\baselineskip}
\begin{lemma}\label{le:cut}
The graph $G[U]$ is $2$-connected.
\end{lemma}
\begin{proof}
Suppose that $U$ has a cut vertex. By Lemma~\ref{sec:move}\textup{(i)} we have $\delta(U)\ge d-2\ge 3$, so every end block of $U$ is $2$-connected, and by $P_{d-2}$ its attachment is joined to any vertex of its interior by a path on at least $q$ vertices in the block. The same holds for the remote blocks of $A$ and of $B$. By Lemma~\ref{le:contact}, the interior of every end block of $U$ has a neighbour in $A$ and a neighbour in $B$. Let $K$ be the graph obtained from $U$ by deleting the interiors of all its end blocks. Every path in $U$ with both ends in $K$ lies in $K$, since entering and leaving the interior of an end block would force a second visit to its attachment. Thus $K$ is connected and contains the attachments of all end blocks of $U$. To apply Lemma~\ref{le:links} in $A$, we need two distinct vertices of $A$ outside the interiors of its remote blocks.

\begin{claim}\label{cl:no-interior-edge}
No edge joins the interior of an end block of $U$ to the interior of a remote block of $A$ or of $B$.
\end{claim}
\begin{proof}
Suppose that an edge joins the interior of an end block $L_1$ of $U$ to the interior of a remote block $E$ of $A$, and let $L_2$ be another end block of $U$. Starting at $a$, reach the attachment of $E$ in $A$ outside the interior of $E$, traverse $E$ to the given edge, traverse $L_1$ to its attachment, join it in $K$ to the attachment of $L_2$, traverse $L_2$ to a vertex with a neighbour in $B$ and continue through $B$ to $b$. Each of the blocks $E,L_1,L_2$ contributes at least $q$ vertices. They are disjoint, except that $L_1$ and $L_2$ may share their attachment, and $b$ lies in none of them. Hence the path has at least $3q=F_d$ vertices, a contradiction. For a remote block of $B$ we argue in the same way with the roles of the two sides exchanged.
\end{proof}

\Needspace*{12\baselineskip}
\begin{claim}\label{cl:distinct-entries}
For any two distinct end blocks $L_1,L_2$ of $U$, there are distinct vertices $p_1,p_2\in A$ such that $p_i$ has a neighbour in the interior of $L_i$ for $i\in\{1,2\}$.
\end{claim}
\begin{proof}
Suppose not. Both interiors have neighbours in $A$, so the same vertex $p_0$ is the only neighbour in $A$ of each. By Lemma~\ref{le:sides}\textup{(i)}, the coordinate line through $p_0$ in the chosen direction contains one vertex from each interior. Neither vertex can have a neighbour in $B$, since it too would lie on this line. All other vertices of the two interiors have no neighbour in $A$ and at most one in $B$. Thus each interior vertex has degree at least $d-1$ in its block.

Join $a$ to $p_0$ in $A$, enter the interior of $L_1$ and traverse $L_1$ to its attachment. Continue in $K$ to the attachment of $L_2$. Traverse $L_2$ to a vertex with a neighbour in $B$ and continue to $b$. By $P_{d-1}$ we can use at least $r$ vertices of each block. The blocks share at most one vertex and contain neither $a$ nor $b$, so the path has at least $2r+1$ vertices, a contradiction.
\end{proof}

We use the block tree to control how the attachments of two end blocks are joined in $K$.

\begin{claim}\label{cl:short-branches}
Let $P$ be a path in the block tree of $U$ all of whose internal nodes have degree two in the tree. At most one internal node of $P$ is a block, and any such block is a bridge.
\end{claim}
\begin{proof}
Suppose that an internal node of $P$ is a $2$-connected block $W'$ with cut vertices $w_1,w_2$. Deleting the node $W'$ from the block tree leaves two components. For $i\in\{1,2\}$, choose an end block $L_i'$ in the component containing $w_i$. Starting at $a$, reach a neighbour of the interior of $L_1'$ in $A$, traverse $L_1'$ to its attachment, continue to $w_1$, traverse $W'$ to $w_2$, continue to the attachment of $L_2'$, traverse $L_2'$ to a vertex with a neighbour in $B$ and continue to $b$. All vertices of $W'$ other than $w_1,w_2$ have degree at least $d-2$ in $W'$, so by $P_{d-2}$ each of the three blocks contributes at least $q$ vertices. At most two vertices are counted twice, and $a,b$ lie outside the three blocks, so this $a$--$b$ path has at least $3q$ vertices, a contradiction.

Thus every internal node of $P$ that is a block is a bridge. If two such blocks occurred, two successive ones would share a cut vertex lying in just these two bridges. This vertex would have degree two in $U$, contrary to $\delta(U)\ge 3$.
\end{proof}

If $U$ has exactly two end blocks $L_1,L_2$, the block tree is a path. By Claim~\ref{cl:short-branches}, their attachments $c_1,c_2$ coincide or are joined by a bridge, so $K$ has at most two vertices.

If $U$ has at least three end blocks, root the block tree at a leaf. Among the nodes of degree at least three choose a node $W$ farthest from the root. Call the components obtained by deleting $W$ from the tree the \emph{branches} at $W$. Choose two branches not containing the root. Each leads to a single end block $L_i$ with attachment $c_i$, for $i\in\{1,2\}$, and all internal nodes on the path from $W$ to $L_i$ have degree two. If $W$ is a cut vertex $w$, then by Claim~\ref{cl:short-branches} either $c_i=w$ or $c_iw$ is a bridge. If $W$ is a block, it contains at least three cut vertices and is $2$-connected. The two branches meet $W$ at distinct cut vertices $w_1,w_2$, and again either $c_i=w_i$ or $c_iw_i$ is a bridge.

In either case choose $p_1,p_2$ as in Claim~\ref{cl:distinct-entries}. By Claim~\ref{cl:no-interior-edge} they lie outside the interiors of all remote blocks of $A$. Applying Lemma~\ref{le:links} with no block excluded, we obtain disjoint paths $R_a,R_c$ in $A$ avoiding all these interiors. They join $p_1,p_2$, in some order, to $a$ and to the attachment $c$ of a remote block $E$ of $A$, with $R_a$ ending at $a$ and $R_c$ at $c$. Let $Z$ be the set of vertices outside $A$ with a neighbour in the interior of $E$.

\begin{claim}\label{cl:three-in-K}
We have $Z\subseteq V(K)$ and $|Z|\ge 3$.
\end{claim}
\begin{proof}
If $Z$ meets $B$, follow $R_a$ from $a$, traverse $L_1,L_2$ in the appropriate order, joining their attachments in $K$, and follow $R_c$ to $c$. Traverse $E$ to a vertex with a neighbour in $B$ and continue to $b$. Each of $L_1,L_2,E$ contributes at least $q$ vertices. Only $L_1,L_2$ can share a vertex, and $b$ lies outside all three blocks, so the path has at least $3q$ vertices, a contradiction. Thus $Z\subseteq U$, and Claim~\ref{cl:no-interior-edge} gives $Z\subseteq V(K)$.

Since $E$ is weak by Lemma~\ref{sec:move}\textup{(ii)}, it has a deficient vertex $x'$ with two neighbours in $Z$. There are other interior vertices since $d_E(x')\ge 3$. One of them has a neighbour in $Z$, as otherwise $\{x',c\}$ would separate them from $b$ in $H$. This gives a third vertex of $Z$, as no vertex of $U$ has two neighbours in $A$.
\end{proof}

By Claim~\ref{cl:three-in-K}, $K$ has at least three vertices. Thus $U$ has at least three end blocks, and the node $W$ is defined. We shall use two end blocks to reach $E$ from $a$ and a third to reach $B$ from $E$.

\Needspace*{14\baselineskip}
\begin{claim}\label{cl:three-end-blocks}
There are three distinct end blocks $L,L',L''$ of $U$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two disjoint paths in $A$ start at $a$ and $c$, avoid the interiors of all remote blocks of $A$ and end at vertices with neighbours in the interiors of $L$ and $L'$, one in each.
\item There are two disjoint paths in $K$. One joins the attachments of $L$ and $L'$ and the other joins a vertex of $Z$ to the attachment of $L''$.
\end{enumerate}
\end{claim}
\begin{proof}
The paths $R_a,R_c$, taken in reverse, give~\textup{(i)} for $L_1,L_2$. Choose an end block $L_3$ in a third branch at $W$. Let $c_3$ be its attachment and let $p_3\in A$ have a neighbour in its interior. By Claim~\ref{cl:no-interior-edge}, $p_3$ lies outside the interiors of all remote blocks of $A$. By Lemma~\ref{le:remote}\textup{(ii)}, we can reach $R_a\cup R_c$ from $p_3$ while avoiding these interiors. At the first vertex of $R_a\cup R_c$ reached, follow the path we meet to its end in $\{a,c\}$. The resulting path replaces one of $R_a,R_c$ and is disjoint from the other. Let $p_j$ be the initial vertex of the unchanged path and let $i$ be the other index in $\{1,2\}$. Then~\textup{(i)} also holds for $L_j,L_3$.

\textbf{Case 1.} $W$ is a cut vertex $w$. Let $R_0$ be the path in $K$ from $c_1$ to $c_2$ with vertex set $\{c_1,w,c_2\}$. If $c_1=c_2=w$, this path has length zero. If some vertex of $Z$ lies outside $R_0$, let $K'$ be its component in $K-w$. The branches of $L_1,L_2$ contribute at most $c_1,c_2$ to $K-w$. Thus $K'$ is disjoint from $R_0$ and lies in a third branch. Since this branch contributes a vertex to $K-w$, it cannot consist of a single end block. Thus the branch contains an end block $L''$ whose attachment is distinct from $w$. Join the chosen vertex of $Z$ to this attachment within the corresponding component of $U-w$. Both ends lie in $K$, so the entire path lies in $K'$. This gives~\textup{(ii)} with $R_0$ as the first path and $L=L_1$, $L'=L_2$.

Suppose now that $Z\subseteq V(R_0)$. By Claim~\ref{cl:three-in-K}, $|Z|\ge 3$, so the vertices $c_1,w,c_2$ are distinct and $Z=\{c_1,w,c_2\}$. The edge $c_jw$ extends to a $c_j$--$c_3$ path in $K-c_i$, possibly ending at $w$ itself. This path and the trivial path at $c_i\in Z$ give~\textup{(ii)} with $L=L_j$, $L'=L_3$ and $L''=L_i$.

\textbf{Case 2.} $W$ is a block. The branch of $L_3$ contains a cut vertex $w_3$ of $W$ distinct from $w_1,w_2$. Let $K^+$ be obtained from $K$ by adding a new vertex $f$ adjacent to all vertices of $Z$. We seek two disjoint $\{c_j,f\}$--$\{c_i,c_3\}$ paths in $K^+$. By Theorem~\ref{th:menger}, it suffices to show that for every vertex $y$ of $K^+$ some path from $\{c_j,f\}$ to $\{c_i,c_3\}$ avoids $y$. This holds for $y=f$, as $K$ is connected.

Let $y\in V(K)$. The graph $W-y$ is connected, as $W$ is $2$-connected. For each $\ell\in\{1,2,3\}$, join $c_\ell$ to $w_\ell$ within the branch of $L_\ell$, using the trivial path if $c_\ell=w_\ell$. These paths lie in $K$ and are pairwise disjoint, so $y$ lies on at most one of them. Hence at least one of $c_i,c_3$ is joined to $W-y$ in $K-y$. If $y\notin\{c_j,w_j\}$, then $c_j$ is joined to $W-y$ in $K-y$ as well, and we are done. If $y\in\{c_j,w_j\}$, then every vertex of $K$ other than $y$ and $c_j$ is joined to $W-y$ in $K-y$, as the branch of $L_j$ contributes at most the vertex $c_j$ to $K-V(W)$ and every other branch contains a cut vertex of $W$ other than $y$. Since $|Z|\ge 3$ by Claim~\ref{cl:three-in-K}, some vertex of $Z$ is joined to $W-y$ in $K-y$, and hence so is $f$ in $K^+-y$. This proves the existence of the two paths.

Deleting $f$ from the two paths, we obtain a path in $K$ from $c_j$ to one of $c_i,c_3$ and a disjoint path from a vertex of $Z$ to the other. Set $L=L_j$. Take $(L',L'')=(L_i,L_3)$ if the first path ends at $c_i$ and $(L',L'')=(L_3,L_i)$ otherwise. In either case both~\textup{(i)} and~\textup{(ii)} hold.
\end{proof}

Choose the blocks and paths given by Claim~\ref{cl:three-end-blocks}. Interchanging $L,L'$ if necessary, follow the path from $a$ to a neighbour of the interior of $L$. Enter $L$, traverse it to its attachment and follow the first path in $K$ to the attachment of $L'$. Traverse $L'$ to an edge leading to the second path in $A$, take this edge and follow the path to $c$.

Let $z_0\in Z$ be the initial vertex of the second path in $K$. Traverse $E$ from $c$ to a vertex of its interior adjacent to $z_0$, take the edge to $z_0$ and follow the second path to the attachment of $L''$. Then traverse $L''$ to a vertex with a neighbour in $B$ and continue through $B$ to $b$. By~\textup{(i)} and~\textup{(ii)} of Claim~\ref{cl:three-end-blocks}, this gives an $a$--$b$ path. Each of $L,L',E,L''$ contributes at least $q$ vertices, and only $L,L'$ can share a vertex. The path therefore has at least $4q-1\ge F_d$ vertices, a contradiction.
\end{proof}

By Lemma~\ref{le:cut} and $P_{d-2}$, any two distinct vertices of $U$ are joined by a path on at least $q$ vertices in $U$. Let $L$ be the remote block of $A$ whose interior contains $x$. By Lemma~\ref{le:inherit}, there is a remote block $M$ of $B$ whose interior lies in the interior of a good remote block of $B\cup U$ and whose deficient vertices all have a neighbour in $U$. Since $M$ is weak, it has a deficient vertex $y$. Thus $x$ and $y$ each have a neighbour in $U$. Let $c$ and $e$ be the attachments of $L$ and $M$, respectively.

Suppose that $x$ and $y$ have distinct neighbours $x'$ and $y'$ in $U$. Join $a$ to $c$ in $A$ outside the interior of $L$, traverse $L$ from $c$ to $x$, go to $x'$, join $x'$ to $y'$ in $U$, go to $y$, traverse $M$ from $y$ to $e$, and join $e$ to $b$ in $B$ outside the interior of $M$. By $P_{d-2}$ we can choose the subpaths in $L$, $U$ and $M$ so that each has at least $q$ vertices, which gives an $a$--$b$ path on at least $3q=F_d$ vertices. Hence $x$ and $y$ have the same unique neighbour $z$ in $U$. In this argument $x$ can be replaced by any vertex in the interior of a remote block of $A$ that has a neighbour in $U$, and similarly for $y$. Therefore every edge between $U$ and the interior of a remote block of $A$ or of $B$ is incident with $z$. Since $z$ has at most one neighbour in each of $A$ and $B$ by Lemma~\ref{sec:move}\textup{(i)}, the only such edges are $xz$ and $yz$.

We record two consequences. First, the interior of every remote block of $A$ has a neighbour in $B$, and the interior of every remote block of $B$ has a neighbour in $A$. Indeed, such a block is weak, and a deficient vertex in it has two neighbours outside its side, at most one of which lies in $U$. Secondly, $y$ is the only deficient vertex of $M$, since every deficient vertex of $M$ has a neighbour in $U$ by Lemma~\ref{le:inherit}. Thus every vertex of $M$ other than $e$ and $y$ has degree at least $d-1$ in $M$, and by $P_{d-1}$ the block $M$ contains an $e$--$y$ path on at least $r$ vertices. To find a second path on at least $r$ vertices in $U$, we first restrict the neighbours of $U-z$ in $A$ and in $B$.

\begin{lemma}\label{le:near}
At most one vertex of $A-c$ has a neighbour in $U-z$. If there is such a vertex, it is the only neighbour of $c$ in $A-I$, where $I$ is the interior of $L$. The analogous statement holds for $B$, $e$ and $M$.
\end{lemma}
\begin{proof}
Suppose that a vertex $w\ne c$ of $A$ has a neighbour in $U-z$. As the attachment of $L$, the vertex $c$ is either a cut vertex of $A$ or the root $a$. In either case it lies outside the interiors of all remote blocks of $A$. The same holds for $w$, since every edge from such an interior to $U$ is incident with $z$. We first note that there is a $c$--$w$ path that meets $A-I$ only in its ends and has at least $q$ vertices in each of $L$ and $U$. Indeed, join $c$ to $x$ in $L$, use the edge $xz$, join $z$ in $U$ to a neighbour of $w$ other than $z$, and continue to $w$.

We apply Lemma~\ref{le:links} to $A$ with $p_1=c$, $p_2=w$ and with $L$ excluded. Suppose that~\textup{(i)} holds, for a remote block $E\ne L$. Joining the two paths given by~\textup{(i)} by the $c$--$w$ path just constructed, we obtain a path from $a$ to the attachment of $E$. Traverse $E$ on at least $q$ vertices to a vertex with a neighbour in $B$ and continue through $B$ to $b$. The blocks $L,U,E$ contribute at least $q$ vertices each. Only $L$ and $E$ can share a vertex, and $b$ lies outside them, so this $a$--$b$ path has at least $3q$ vertices, a contradiction.

Hence~\textup{(ii)} holds. Thus there is a vertex $u\in A\setminus(I\cup\{c\})$ such that the component $C$ of $A-(I\cup\{u\})$ containing $c$ contains neither $a$ nor a vertex in the interior of a remote block of $A$. Moreover, $w\in C\cup\{u\}$, and $A[C\cup\{u\}]$ is a chain of blocks from $u$ to $c$. The internal vertices of this chain are not roots and have all their neighbours in $A$ inside the chain, so they have degree at least $d-2\ge 3$ in it.

Suppose that the chain has an internal vertex. Then it contains a $2$-connected block, and by $P_{d-2}$ it contains a $u$--$c$ path on at least $q$ vertices. Join $a$ to $u$ in $A$ outside $C\cup I$, follow this path to $c$, traverse $L$ from $c$ to $x$ and use the edge $xz$. In $U$, join $z$ to a vertex other than $z$ with a neighbour in $B$, which exists by Lemma~\ref{le:contact}, and continue through $B$ to $b$. The chain, $L$ and $U$ contribute at least $q$ vertices each. Only the chain and $L$ share a vertex, and $b$ lies outside them, so this $a$--$b$ path has at least $3q$ vertices, a contradiction.

Therefore the chain is the single edge $uc$ and $C=\{c\}$. Since $w\in C\cup\{u\}$ and $w\ne c$, we have $w=u$, and $u$ is the only neighbour of $c$ in $A-I$. This proves the statement for $A$. The proof for $B$ is the same with the roles of the two sides exchanged, where $y$, $M$ and $e$ take the place of $x$, $L$ and $c$.
\end{proof}

We now use the fact that a coordinate line has only three vertices. It turns the restriction on the neighbours of $U-z$ into a bound on the number of vertices of $U$ that may have degree less than $d-1$ in $U$.

\begin{proof}[Proof of Theorem~\ref{th:root}]
Let $Z_0$ be the set of vertices of $U-z$ that have a neighbour in $A$ and a neighbour in $B$. We first show that $|Z_0|\le 2$. Since $U$ is a component of $T$, all its neighbours in $A$ lie in $X$ and all its neighbours in $B$ lie in $Y$. By Lemma~\ref{le:sides}\textup{(i)}, these two sets of neighbours lie in two fixed distinct layers. Each $g\in Z_0$ and its neighbours in $A$ and $B$ form a coordinate line in the chosen direction, so $g$ lies in the third layer. Through any given vertex there is only one line in the chosen direction, and it meets the third layer in exactly one vertex. Thus distinct vertices of $Z_0$ have distinct neighbours in $A$ and likewise in $B$. By Lemma~\ref{le:near}, at most two vertices of $A$ have a neighbour in $U-z$, so $|Z_0|\le 2$.

We now find a vertex $g\in U-z$ with a neighbour in $A$ and a $z$--$g$ path on at least $r$ vertices in $U$. We distinguish two cases according to the size of $Z_0$.

\textbf{Case 1.} $|Z_0|\le 1$. If $Z_0$ is nonempty, let $g$ be its unique vertex. Otherwise let $g$ be any vertex of $U-z$ with a neighbour in $A$, which exists by Lemma~\ref{le:contact}. Every vertex of $U$ other than $z,g$ has neighbours in at most one of $A,B$, and hence at most one neighbour outside $U$ by Lemma~\ref{sec:move}\textup{(i)}. Thus it has degree at least $d-1$ in $U$, and $P_{d-1}$, applied to the $2$-connected graph $U$ with roots $z,g$, gives the required path.

\textbf{Case 2.} $Z_0=\{g,g'\}$. The neighbours of $g$ and $g'$ in $A$ are distinct, so by Lemma~\ref{le:near} they are the only vertices of $A$ with a neighbour in $U-z$. The same holds for $B$. By Lemma~\ref{le:sides}\textup{(i)}, every vertex of $U$ adjacent to one of these four vertices lies on the coordinate line in the direction of the chosen coordinate through $g$ or through $g'$, and the only vertices of $U$ on these two lines are $g$ and $g'$. Hence no vertex of $U$ other than $z,g,g'$ has a neighbour outside $U$. As $\delta(U)\ge 3$, the set $U\setminus\{z,g,g'\}$ is nonempty. Let $D$ be a component of the subgraph it induces. All external neighbours of $D$ in $H$ lie in $\{z,g,g'\}$, and $a\notin D\cup\{z,g,g'\}$. By Lemma~\ref{le:boundary}, there is a $z$--$g$ path in $G$ on at least $r$ vertices with all its internal vertices in $D$. This is the required path.

Finally, join $b$ to $e$ in $B$ outside the interior of $M$, follow the $e$--$y$ path on at least $r$ vertices in $M$, use the edge $yz$, follow the $z$--$g$ path on at least $r$ vertices in $U$, go from $g$ to a neighbour in $A$ and continue through $A$ to $a$. The resulting $a$--$b$ path has at least $2r\ge F_d$ vertices. This contradiction completes the proof of Theorem~\ref{th:root}.
\end{proof}

\begingroup
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-2.5ex plus -0.5ex minus -0.2ex}{1.4ex plus 0.2ex}{\normalfont\Large\bfseries}}
\makeatother

\section*{Acknowledgments}

Yongchun Lu was partially supported by the Young Science and Technology Talent Cultivation Program for Doctoral Students of the China Association for Science and Technology (CAST). The research of Ao Fan was supported by the Zhengzhou University Young Student Basic Research Projects (grant number ZDBJ202521).

\section*{Declaration of competing interest}

The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{Use of generative AI}

Generative AI tools were used to assist in discussing proof strategies, in checking proofs and in polishing the language of the manuscript. The authors take responsibility for all content of the manuscript.

\endgroup
\end{document}